\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1.0in,bottom=1.0in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp directed Poincare inequalities and monotonicity testing on the cube},pdfauthor={Tom Light}}
\newcommand{\R}{\mathbb R}

\newcommand{\ga}{\gamma_d}
\newcommand{\dd}{\,d}
\newcommand{\av}[1]{\int #1\dd\ga}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Div}{\operatorname{div}_{\gamma}}

\newcommand{\eps}{\varepsilon}
\newcommand{\W}{\mathcal W}
\newcommand{\one}{\mathbf 1}
\newcommand{\cct}{C_c^\infty}

\newcommand{\la}{L_A}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\tinylog}{\Lambda}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\vspace{-2.5em}Sharp directed Poincar\'e inequalities and\\ monotonicity testing on the cube}
\author{Tom Light}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Let $d_p(f)$ be the $L^p$ distance from $f$ on $[0,1]^d$ to the coordinatewise nondecreasing functions. We prove Ferreira Pinto Jr.'s conjecture that $d_1(f)$ is bounded by a universal constant times the integral of the Euclidean norm of the negative part of the gradient. The optimal constant is $1/2$ in every dimension. For the corresponding $L^2$ inequality it is $1/\pi$. Our Gaussian approximation theorem gives the sharp $L^1$ constant $\sqrt{\pi/2}$ for every fixed nonempty proper closed convex constraint on the gradient.

We also test monotonicity using exact function values. Let $R=M/\epsilon\ge1$ for Euclidean Lipschitz bound $M$ and distance threshold $\epsilon$. For $1\le p\le2$, an adaptive one-sided tester uses $O(R^2\log(2d))$ queries. A nonadaptive two-sided tester uses $O(R^2\log(2d)\log(2R\log(2d)))$. We detect a negative coordinate by estimating a sum of cubes from three signed differences. At fixed $R$, the resulting bounds rule out a polynomial lower bound in $d$ in the general query model. For fixed $d$ and $1\le p<\infty$ the optimal query complexity is $\Theta_{d,p}(R^{pd/(d+p)})$ as $R\to\infty$. We also give matching bounds for prescribed $L^1$ comparisons in a high-dimensional regime and estimate $d_p(f)$ with a multiplicative factor $o(d)$ and an additive tolerance.
\end{abstract}
\section{Introduction}
How much does a function have to change to become nondecreasing in every coordinate? We study two ways of answering this question. The first bounds the distance by integrating local decreases. The second determines what one can infer from a small number of evaluations of the function.

Fix an integer $d\ge1$ and put $Q=[0,1]^d$ with Lebesgue measure $dx$. For $x,y\in\R^d$, write $x\preceq y$ if $x_i\le y_i$ for every $i$. For $1\le p<\infty$ define
\[
 \mathcal M_p=\{g:Q\to\R:\ g\in L^p(Q),\quad
                  x\preceq y\ \Longrightarrow\ g(x)\le g(y)\},\qquad
 d_p(f)=\inf_{g\in\mathcal M_p}\|f-g\|_{L^p(Q)} .
\]
Here $\|h\|_{L^p(Q)}^p=\int_Q|h|^p\dd x$, and membership in $\mathcal M_p$ requires a representative satisfying the displayed order condition. Throughout, monotonicity means coordinatewise nondecrease. We use $\one_E(x)=1$ for $x\in E$ and $0$ otherwise. For $v\in\R^d$, let $|v|=(\sum_i v_i^2)^{1/2}$ and $v\cdot w=\sum_i v_i w_i$ for $w\in\R^d$.

A function is Lipschitz if $|f(x)-f(y)|\le L|x-y|$ for some finite $L$ and all $x,y$ in its domain. Set $t_-=\max\{-t,0\}$ and $t_+=\max\{t,0\}$ for real $t$. Write $v^-=((v_i)_-)_{i=1}^d$ and
$\nabla^- f=(\nabla f)^-$, where $\nabla f=(\partial_1 f,\ldots,\partial_d f)$ exists almost everywhere by Rademacher's theorem \cite[Section~3.1]{EG}.

Ferreira Pinto Jr.\ \cite[Theorem~1.2]{P23} showed that, for every Lipschitz $f:Q\to\R$ and a universal constant $C_{\rm sum}$,
\begin{equation}\label{old1}
 d_1(f)\le C_{\rm sum}\int_Q\sum_{i=1}^d(\partial_i f)_-\dd x
\end{equation}
and asked in \cite[Conjecture~1.8]{P23} and \cite[Conjecture~4.43]{Thesis} whether one could use $|\nabla^-f|$ in place of the sum. In subsequent work \cite[Theorem~1.1 and Section~1.3]{P24} he proved
\begin{equation}\label{old2}
 d_2(f)^2\le C_{\rm sq}\int_Q |\nabla^- f|^2\dd x
\end{equation}
with $C_{\rm sq}$ independent of $d$ and left the $L^1$ question open. The comparison $\sum_i(v_i)_-\le\sqrt d\,|v^-|$ in \eqref{old1} costs a factor $\sqrt d$. On the line, $f(t)=-\min\{t,h\}$ for $0<h<1$ has $\|(f')_-\|_2/\|(f')_-\|_1=h^{-1/2}$. Thus a bound in terms of the square integral in \eqref{old2} need not control the quantity in the conjecture. Our first result gives the requested estimate with the optimal constant.

\begin{thm}\label{cube}
Every Lipschitz function $f:Q\to\R$ satisfies
\begin{equation}\label{goal}
 d_1(f)\ \le\ \frac12\int_Q
 \left(\sum_{i=1}^d(\partial_i f)_-^2\right)^{1/2}\dd x .
\end{equation}
The factor $1/2$ is optimal for each $d\ge1$. Inequality \eqref{goal} is strict when its right side is positive, with the improvement \eqref{defcube}.
\end{thm}

We deduce Theorem~\ref{cube} from an approximation result in Gaussian space. Write
\[
 d\ga(x)=(2\pi)^{-d/2}e^{-|x|^2/2}\dd x,\qquad
 \|v\|_p=\left(\av{|v|^p}\right)^{1/p},\qquad \bar v=\av{v}.
\]
Integrals against $\ga$ are over $\R^d$. We use these norms for scalar, vector and matrix fields, with $|M|^2=\sum_{ij}M_{ij}^2$ for a matrix. Set
\[
 H=L^2(\ga),\qquad V=W^{1,2}(\ga)
 =\{F\in H:\partial_iF\in H,\ 1\le i\le d\},\qquad
 \|F\|_V^2=\|F\|_2^2+\|\nabla F\|_2^2 .
\]
The derivatives in $V$ are distributional derivatives in Lebesgue coordinates, so $\int F\,\partial_i\psi\dd x=-\int(\partial_iF)\psi\dd x$ for each smooth compactly supported test function $\psi$. For a nonempty closed convex $K\subseteq\R^d$ put
$r_K(p)=\inf_{y\in K}|p-y|$.

\begin{thm}\label{gaussian}
For every $F\in V$ and every such $K$, there exists $G\in V$ with $\bar G=\bar F$ and $\nabla G(x)\in K$ for $\ga$-almost every $x$, such that
\begin{equation}\label{gaussineq}
 \|F-G\|_1\le\sqrt{\pi/2}\,\av{r_K(\nabla F)} .
\end{equation}
For \emph{each fixed} nonempty closed convex $K\subsetneq\R^d$ the best constant in \eqref{gaussineq} is $\sqrt{\pi/2}$, even if the mean constraint is dropped. If $K=\R^d$ one may take $G=F$. If $\int r_K(\nabla F)\dd\ga>0$, inequality \eqref{gaussineq} can be made strict, as quantified in \eqref{defgauss}.
\end{thm}

For $K=\{0\}$, the gradient constraint and the mean condition force $G=\bar F$ almost everywhere by \eqref{poincare}. In this case \eqref{gaussineq} is the classical Gaussian $L^1$ inequality obtained from Pisier's inequality \cite{Pisier}. See \cite[Theorem~1.1, (1.2)]{BV} with $\Psi(t)=|t|$ and $\int_{\R}|x|\dd\gamma_1(x)=\sqrt{2/\pi}$. For $K=\{p:|p|\le L\}$, $L\ge0$, the right side involves $(|\nabla F|-L)_+$ and $G$ has an $L$-Lipschitz representative. Indeed local mollification preserves the gradient bound, and passing to the limit at Lebesgue points gives the Lipschitz bound on a dense set.

Following the directed heat equation approach of \cite{P24}, we start at $F$ and evolve by the regularized equation \eqref{flow}. Its flux is determined by the difference between the gradient and its nearest point in $K$. The time derivative solves a linear equation with the same coefficient matrix as the gradient components in \eqref{two}. We use the same operator to control the residual and evolve a test function backwards. The resulting estimate for the $L^1$ norm of the time derivative is integrable at zero and yields the constant in \eqref{gaussineq}.

\subsection*{Query bounds}
We use the model of \cite[Definition~1.3]{P24}. Given a distance threshold $\epsilon>0$, a tester accepts a monotone input with probability at least $2/3$ and rejects a far input, defined by $d_p(f)\ge\epsilon$, with probability at least $2/3$. A value query returns $f(x)$. A directional query returns $v\cdot\nabla f(x)$ or an undefined symbol at a point of nondifferentiability. We count oracle calls and assume exact real answers. At a boundary point $x$ we interpret differentiability relative to $Q$, so $f(x+h)=f(x)+\nabla f(x)\cdot h+o(|h|)$ as $h\to0$ with $x+h\in Q$. The upper bounds using derivatives only sample interior points almost surely. One-sided testers accept monotone inputs with probability one. Nonadaptive testers choose all queries before seeing any answers. We assume a Euclidean Lipschitz bound $M$ and use the notation
\[
 |f(x)-f(y)|\le M|x-y|,\qquad R=M/\epsilon\ge1,\qquad
 \tinylog(d,R)=1+\log\min\{\sqrt d,R\}.
\]
Logarithms are natural unless a base is indicated. For nonnegative quantities, $A=O(B)$ and $A=\Omega(B)$ mean $A\le CB$ and $A\ge cB$, respectively, for positive constants in the stated range. We write $A=\Theta(B)$ when both hold. Subscripts specify allowed dependence. The notation $\operatorname{poly}_p(d,1/\alpha)$ means at most $C_p(d+1/\alpha)^{c_p}$ for constants depending only on $p$. We state our results separately for growing and fixed dimension.

\begin{thm}\label{joint}
Fix $1\le p<\infty$ and put $r=\max\{2,p\}$. There are two $L^p$ monotonicity testers using only function values. They have the following worst-case query bounds
\begin{align}
 \text{adaptive, one-sided}\quad &O_p\big(R^r\log(2d)\big),\label{adaptive}\\
 \text{nonadaptive, two-sided}\quad &O_p\big(R^r\log(2d)\log(2R\log(2d))\big).\label{nonadaptive}
\end{align}
The first rejects only after observing $f(x)>f(x+h e_i)$, where $e_i$ is a coordinate unit vector and $h>0$. For $1\le p\le2$ the constants can be taken absolute.
\end{thm}

In particular, fix $M=1$, $0<\epsilon\le1$ and $1\le p<\infty$. Even the nonadaptive two-sided bound is $d^{o(1)}$, meaning that it is $o(d^c)$ for every $c>0$. Thus the polynomial dimension lower bound sought in \cite[Problem~8.1]{Thesis} cannot hold at fixed proximity in this model. This conclusion allows two-sided error or adaptive queries. It does not settle the nonadaptive one-sided case or the role of adaptivity in \cite[Question~8.3]{Thesis}.

Theorem~\ref{joint} uses several signed differences at the same point. A random coordinate restriction can make one negative component dominate the remaining squared norm. Three correlated directions estimate the signed sum of cubes on this restriction. An adaptive algorithm can then locate and directly check a decreasing coordinate. The query bounds concern exact answers. The construction may require very small steps and does not give a polylogarithmic bound on bit complexity.

We next require that the algorithm specify all comparable pairs in advance and reject only upon observing a decrease. For $p=1$ this yields an alternative dependence on $R$, at the cost of a larger power of $d$.

\begin{thm}\label{high}
For $1\le p<\infty$ there is a nonadaptive one-sided tester using only comparisons $f(x)>f(y)$ at prescribed pairs $x\preceq y$. Its number of value queries is at most
\begin{equation}\label{upperqueries}
 \begin{cases}
 O(\sqrt d\,R\,\tinylog(d,R)), &p=1,\\
 O_p(\sqrt d\,R^p), &1<p<\infty .
 \end{cases}
\end{equation}
No modulus of continuity of the gradient is needed. The bounds also hold with directional queries alone.
\end{thm}

For comparison, \cite[Theorem~1.4]{P23} gives $O(dR)$ partial derivative queries in the $L^1$ problem under our promise. The Euclidean Lipschitz bound implies the $\ell^1$ Lipschitz bound used there, since $|v|\le\sum_i|v_i|$. Theorem~3.2 of \cite{P24} gives $O(\sqrt d\,R^2\log(2d))$ directional queries for $L^2$, hence for $L^1$. The passage to values in \cite[Section~1.1]{P24} uses an additional smoothness bound. Section~\ref{uppersec} reweights random coordinate subsets and randomizes the spatial scale of the comparisons. The latter step uses a square-summable error estimate for finite differences. The smallest step can be exponentially small in a polynomial in $d,R$.

\begin{thm}\label{lower}
Consider a random list, chosen before receiving answers, of comparisons $f(x)>f(y)$ with $x\preceq y$ and tests $v\cdot\nabla f(x)<0$ with $v\succeq0$. Suppose rejection requires a witnessed violation in the list. For any fixed $0<\beta<1$, if $d$ is sufficiently large depending on $\beta$ and
\[
                 8\le R\le \exp(d^{1-\beta}),
\]
an $L^1$ tester of this kind needs $\Omega_\beta(\sqrt d\,R\,\tinylog(d,R))$ tests. This counts the number of prescribed tests, allowing arbitrary dependence between them.
\end{thm}

A derivative-pair tester in \cite[Definition~4.1]{P24} samples tests independently from one distribution and rejects if any test detects a violation. Each test uses at most two queries. In this model Theorems~\ref{high} and~\ref{lower} match for $p=1$ in the stated range, since the upper bound also uses independent trials. Theorem~\ref{lower} counts prescribed tests. In particular, it gives no such lower bound on the number of distinct values needed by an algorithm that compares every pair among the values it obtains. Section~\ref{lowersec} explains why the logarithm appears and why a restriction on $R$ matters.

\begin{thm}\label{fixed}
For every fixed $d\ge1$ and $1\le p<\infty$, as $R\to\infty$, the optimal worst-case number of queries is
\begin{equation}\label{fixedrate}
                     \Theta_{d,p}\big(R^{pd/(d+p)}\big).
\end{equation}
The upper bound uses nonadaptive one-sided value queries. The lower bound allows adaptive, two-sided testers using both kinds of queries.
\end{thm}

For $p=1$ this attains the lower-bound exponent of \cite[Theorems~1.6 and 6.4]{P23}, including removal of the logarithmic loss in the line upper bound of \cite[Theorem~1.5]{P23}. We prove the lower bound directly under the Euclidean promise. The constants in \eqref{fixedrate} depend on $d$. The two regimes cannot be interchanged.

\begin{thm}\label{estimate}
Fix $1\le p<\infty$. If $M=1$ and $0<\alpha<1$, a randomized algorithm using $\operatorname{poly}_p(d,1/\alpha)$ value queries outputs $\widehat D$ such that with probability at least $2/3$,
\begin{equation}\label{estimateineq}
 d_p(f)-\alpha\le\widehat D\le \nu\,d_p(f) .
\end{equation}
Put $L=\log(2+d)$ and let $\theta_p=1/p$ for $1<p\le2$ and $\theta_p=1$ otherwise. For the adaptive and nonadaptive algorithms, respectively, we may take
\[
  \nu=O_p\big((d\log(2+L)/L)^{\theta_p}\big),\qquad
  \nu=O_p\big((d\log(2+L)/\sqrt L)^{\theta_p}\big).
\]
\end{thm}

Both factors are $o(d)$. This answers \cite[Question~8.2]{Thesis} for every fixed finite $p$. In particular \eqref{estimateineq} forces an output of zero on a monotone input whenever the guarantee holds. Theorems~\ref{fixed} and~\ref{estimate} use separate arguments on finite grids. The first caps possible decreases along dyadic edges by probing transverse nets. The second estimates distances on blocks of coordinates via matchings of violating pairs. Neither algorithm requires evaluating a solution of a differential equation. The exact dimension dependence of unrestricted testing at fixed proximity remains open.

\paragraph{How the proofs fit together.}
Sections~\ref{transfer}--\ref{existence} prove the analytic results. For $1\le p\le2$, a reader interested only in Theorem~\ref{joint} can start with the elementary square estimate \eqref{sharp2} in Section~\ref{blockssec}, then read Lemma~\ref{square} and Section~\ref{sketchsec}. The sharper dependence on $R$ in Theorem~\ref{high} at $p=1$ uses Theorem~\ref{cube}. Sections~\ref{fixedsec} and~\ref{approxs} depend on the grid estimates of Section~\ref{blockssec} and can be read independently of the diffusion.
\section{Passage to the cube and optimality}\label{transfer}
\begin{proof}[Proof of Theorem~\ref{cube} from the upper bound in Theorem~\ref{gaussian}]
Let
\[
 \varphi(t)=(2\pi)^{-1/2}e^{-t^2/2},\qquad
 \Phi(t)=\int_{-\infty}^t\varphi(u)\dd u,\qquad
 T(x)=(\Phi(x_1),\ldots,\Phi(x_d)).
\]
The substitution $y=T(x)$ gives $dy=d\ga(x)$. Take $K=[0,\infty)^d$ and $F=f\circ T$. Since $F$ is bounded and Lipschitz, $F\in V$. By Rademacher's theorem \cite[Section~3.1]{EG} and the change of variables, $f$ is differentiable at $T(x)$ for $\ga$-almost every $x$. The chain rule and $r_K(v)=|v^-|$ give
\begin{equation}\label{transport}
 r_K(\nabla F(x))^2
 =\sum_{i=1}^d\varphi(x_i)^2(\partial_i f(T(x)))_-^2
 \le (2\pi)^{-1}|\nabla^- f(T(x))|^2.
\end{equation}

Take $G$ from Theorem~\ref{gaussian}. To pass from weak derivatives to pointwise monotonicity, let
$U=\max\{\min_Q f,\min\{G,\max_Q f\}\}$. Then $|F-U|\le|F-G|$ and $\partial_i U=\one_{\{\min_Q f<G<\max_Q f\}}\partial_i G\ge0$ almost everywhere by the truncation rule in the proof of Lemma~\ref{chain}. Fix a nonnegative smooth function $\rho$ of integral one supported in the unit ball, set $\rho_n(x)=n^d\rho(nx)$ and let $U_n=\rho_n*U$, using Lebesgue convolution. We have
\[
 \partial_i U_n=\rho_n*(\partial_i U)\ge0,\qquad
 \|U_n-U\|_1\longrightarrow0 .
\]
The convergence follows at Lebesgue points \cite[Section~1.7]{EG} and then in $L^1(\ga)$ by boundedness. For $0<\eta<1/2$ define on the closed cube
\[
 g_{n,\eta}(y)=U_n\big((\Phi^{-1}(\eta+(1-2\eta)y_i))_{i=1}^d\big).
\]
This is bounded and coordinatewise nondecreasing. For fixed $n$, dominated convergence as $\eta\downarrow0$ gives
$d_1(f)\le \lim_{\eta\downarrow0}\|f-g_{n,\eta}\|_{L^1(Q)}=\|F-U_n\|_1$.
Let $n\to\infty$ and use \eqref{gaussineq} and \eqref{transport} to get
\[
 d_1(f)\le \|F-G\|_1
 \le \frac{\sqrt{\pi/2}}{\sqrt{2\pi}}\int_Q|\nabla^- f|\dd x .
\]

For $0<h<1/2$ set $f_h(x)=\min\{1,((1/2+h-x_1)/(2h))_+\}$ and $f_0(x)=\one_{\{x_1<1/2\}}$. Then
\[
 \int_Q |\nabla^- f_h|\dd x=1,\qquad
 \|f_h-f_0\|_{L^1(Q)}=2\int_0^h\frac{h-s}{2h}\dd s=h/2 .
\]
Fix a monotone representative of $g\in\mathcal M_1$. For $0<t<1/2$, comparison along a line parallel to the first axis gives
\[
 |1-g(t,x')|+|g(1-t,x')|
 \ge 1+g(1-t,x')-g(t,x')\ge1 ,
\]
where $x'=(x_2,\ldots,x_d)$ is omitted for $d=1$. Integration gives $d_1(f_0)\ge1/2$, with equality for $g=0$. Since $|d_1(f_h)-d_1(f_0)|\le h/2$, \eqref{goal} is sharp.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{gaussian} for a fixed $K$]
Choose $b\notin K$ and minimize $|b-y|$ over $y\in K$. A minimizer $a$ exists by restricting to a sufficiently large closed ball. For $n=(b-a)/|b-a|$, differentiation of the squared distance along segments in $K$ gives
\[
 (y-a)\cdot n\le0\quad(y\in K),\qquad r_K(a+sn)=s\quad(s\ge0).
\]
Indeed $|a+sn-y|^2\ge s^2$ and $y=a$ attains equality. For $h>0$ put
\[
 H_h(t)=\max\{-1/2,\min\{t/(2h),1/2\}\},\qquad
 F_h(x)=a\cdot x+H_h(n\cdot x).
\]
Both $F_h$ and $G_0(x)=a\cdot x$ belong to $V$ and have mean zero. If $G\in V$ and $\nabla G\in K$ almost everywhere, $t\mapsto v_z(t)=G(z+tn)-a\cdot(z+tn)$ has a nonincreasing representative on almost every line indexed by $z\in n^\perp=\{z\in\R^d:z\cdot n=0\}$. Indeed $G$ belongs to $W^{1,2}$ on bounded boxes since the Gaussian density is bounded below there. The derivative of $v_z$ is $(\nabla G-a)\cdot n\le0$ by absolute continuity on lines in rotated coordinates \cite[Section~4.9]{EG}. For $t>0$,
\[
 |H_h(t)-v_z(t)|+|-H_h(t)-v_z(-t)|
 \ge 2H_h(t)+v_z(-t)-v_z(t)\ge 2H_h(t).
\]
Gaussian measure factors into the standard normal on the line and the standard Gaussian on $n^\perp$ (a point if $d=1$). Thus $G_0$ attains the minimum even without the mean restriction, and
\[
 \inf_{\substack{G\in V\\ \nabla G\in K\ {\rm a.e.}}}
      \|F_h-G\|_1=\int_{\R}|H_h|\dd\gamma_1\ \longrightarrow\ \tfrac12,\qquad
 \av{r_K(\nabla F_h)}=\frac{1}{2h}\int_{-h}^h\varphi(t)\dd t
 \ \longrightarrow\ (2\pi)^{-1/2}
\]
as $h\downarrow0$. Their ratio tends to $\sqrt{\pi/2}$, so no smaller constant works for this $K$. This argument uses no interior or boundedness assumption on $K$.
\end{proof}

\section{A diffusion for the gradient constraint}\label{flowsec}
For now, let $F\in\cct(\R^d)$ be smooth with compact support and let $K$ be the convex hull of finitely many points, with $0\in K$. Here $C_c^\infty(\R^d)$ denotes the smooth functions vanishing outside a compact set. We allow $K$ to have empty interior. In Section~\ref{limits} we remove both restrictions.

\subsection{A common derivative for spatial and time directions}
The evolution below depends on the discrepancy between a gradient and its projection onto $K$. We first establish a chain rule for this discrepancy that applies even if the gradient lies on an interface between two projection regions on a set of positive measure.
Write $\Pi(p)$ for the unique point of $K$ nearest to $p$, put $D(p)=p-\Pi(p)$ and abbreviate $r=r_K=|D|$. Existence follows by compactness and uniqueness by strict convexity of squared distance in the point being minimized over. Differentiating along the segment from $\Pi(p)$ to $y\in K$ gives
\begin{equation}\label{projection}
 D(p)\cdot (y-\Pi(p))\le0,\qquad
 D(p)\cdot p\ge |D(p)|^2 .
\end{equation}
The second inequality uses $y=0$. Applying the first inequality at $p,p'$ with $y=\Pi(p'),\Pi(p)$, respectively, shows that
\begin{equation}\label{firm}
 (D(p)-D(p'))\cdot(p-p')\ge|D(p)-D(p')|^2.
\end{equation}
Thus $D$ is $1$-Lipschitz. Also $\nabla(r^2/2)=D$. Indeed evaluating the two squared distances at each other's minimizer bounds $r(p+h)^2-r(p)^2$ between $2D(p+h)\cdot h-|h|^2$ and $2D(p)\cdot h+|h|^2$.

\begin{lem}\label{chain}
There is a Borel matrix field $B$ on $\R^d$ with
\begin{equation}\label{bd}
 B(p)^\top=B(p)=B(p)^2,\qquad B(p)D(p)=D(p).
\end{equation}
Let $\Omega\subseteq\R^m$ be open and $q\in W^{1,2}_{\rm loc}(\Omega;\R^d)$, meaning that $q$ and its first weak derivatives are square integrable on compact subsets of $\Omega$. The same $B$ satisfies, for every coordinate $j$,
\begin{equation}\label{chainid}
 \partial_j[D(q)]=B(q)\partial_j q\quad\text{almost everywhere in }\Omega .
\end{equation}
\end{lem}
\begin{proof}
Write $K=\operatorname{conv}\{v_1,\ldots,v_N\}$. Here $\operatorname{conv}\{v_i\}_{i=1}^N=\{\sum_i\theta_i v_i:\theta_i\ge0,\ \sum_i\theta_i=1\}$. For each nonempty index set $J\subseteq\{1,\ldots,N\}$ fix one $a_J\in\{v_i:i\in J\}$ and let $B_J$ be the orthogonal projection onto
$\operatorname{span}\{v_i-a_J:i\in J\}^{\perp}$.
For any $p$, choose a representation $\Pi(p)=\sum_{i\in J}\theta_i v_i$ with $\theta_i>0$ and $\sum_{i\in J}\theta_i=1$. The nonpositive numbers $D(p)\cdot(v_i-\Pi(p))$ in \eqref{projection} have weighted sum zero. Hence they all vanish, so
\[
 D(p)=B_J(p-a_J).
\]
The finitely many closed sets $E_J=\{p:D(p)=B_J(p-a_J)\}$ cover $\R^d$. Take $B(p)=B_J$ for the first such set in a fixed ordering. This gives \eqref{bd}, including at points belonging to several sets.

We recall the locality used here. A Sobolev function has a representative absolutely continuous on almost every segment parallel to each coordinate axis in a box compactly contained in its domain \cite[Section~4.9]{EG}. Lipschitz composition therefore preserves local $W^{1,2}$ regularity, with the derivative bounded on each such line by the Lipschitz constant times the speed. A scalar absolutely continuous function has derivative zero almost everywhere on its zero set, by differentiability at density points. Applying this fact on lines to differences shows that the weak derivatives of two Sobolev functions agree almost everywhere on their coincidence set. Apply it componentwise to $D(q)$ and $B_J(q-a_J)$ on $\{q\in E_J\}$. Finiteness gives \eqref{chainid} simultaneously for all $j$. The same line argument gives $\nabla v_+=\one_{\{v>0\}}\nabla v$ for the positive part of a scalar Sobolev function.
\end{proof}

\subsection{Equations for the gradient and the speed}
For $T>0$ write $L^2_T X=L^2(0,T;X)$ for square-integrable functions with values in a Hilbert space $X$, and $H^1_T X=\{v\in L^2_T X:v_s\in L^2_T X\}$, where $v_s$ is the weak time derivative and $\|v\|_{L^2_T X}^2=\int_0^T\|v(s)\|_X^2\dd s$. The inner product on $H$ is $(v,w)=\int vw\dd\ga$. For vector fields we use $(v,w)=\int v\cdot w\dd\ga$. Regard $H$ as a subspace of the dual $V^*$ by this pairing and put
\[
 \W_T=\{v\in L^2_T V:v_s\in L^2_T V^*\},\qquad \|v\|_{\W_T}^2=\int_0^T(\|v\|_V^2+\|v_s\|_{V^*}^2)\dd s .
\]
The density of smooth compactly supported functions in $V$ follows by cutting off on expanding balls and mollifying on compact sets, where the Gaussian density is bounded above and below by positive constants. For $v,w\in\W_T$ we use their continuous $H$-valued representatives and the rule
\begin{equation}\label{timerule}
 \frac{d}{ds}(v,w)=\ip{v_s}{w}+\ip{w_s}{v}.
\end{equation}
Here $\ip{\cdot}{\cdot}$ denotes the $V^*,V$ pairing. The Hilbert triple product rule \cite[Theorems~6.41--6.42]{Hunter} applies since $V\subset H\subset V^*$ are continuous dense embeddings of separable Hilbert spaces. The scalar product in \eqref{timerule} is absolutely continuous.

For $U\in H^d$ define $\Div U\in V^*$ by
$\ip{\Div U}{\psi}=-\int U\cdot\nabla\psi\dd\ga$ for $\psi\in V$. On smooth fields this is $\sum_j(\partial_j U_j-x_jU_j)$. For a bounded measurable symmetric matrix field $A=A(s,x)$ define $\la$ at time $s$ by
\begin{equation}\label{op}
 \la v=\Div(A\nabla v),\qquad
 \ip{\la v}{\psi}=-\av{\nabla\psi\cdot A\nabla v},\qquad v,\psi\in V.
\end{equation}

Fix $0<\eps\le1$. Our regularized equation is
\begin{equation}\label{flow}
 b(p)=D(p)+\eps p,\qquad
 u_s=\Div b(\nabla u),\qquad u(0)=F .
\end{equation}
The next proposition identifies the equation for each gradient component and for the speed $u_s$. Section~\ref{estsec} combines the two to estimate $\|u_s\|_1$. Section~\ref{existence} constructs the solution and justifies differentiation.

\begin{prop}\label{propflow}
Equation \eqref{flow} has a unique solution $u\in H^1_T V$ with equality in $L^2_T V^*$. Write
\begin{equation}\label{qz}
 q=\nabla u,\qquad z=u_s,\qquad A=B(q)+\eps I_d ,
\end{equation}
where $I_d$ is the identity matrix. Each $q_j\in L^2_T V\cap H^1_T H$ and $z\in\W_T$. In $L^2_T V^*$ we have
\begin{equation}\label{two}
 (q_j)_s=\la q_j-b_j(q),\qquad z_s=\la z .
\end{equation}
For every $0\le s\le T$,
\begin{equation}\label{bounds}
 \overline{u(s)}=\bar F,\qquad\overline{z(s)}=0,\qquad
 \|q(s)\|_2\le\|\nabla F\|_2 .
\end{equation}
\end{prop}

The commutator $\partial_j\Div U=\Div(\partial_j U)-U_j$ proved in \eqref{commute} accounts for the term $-b_j(q)$ in \eqref{two}. The derivative in time produces no such term. The same matrix $A$ appears in both equations by Lemma~\ref{chain} applied on $(0,T)\times\R^d$.

We also need a linear equation with this matrix. By \eqref{bd},
\begin{equation}\label{elliptic}
 \eps |\xi|^2\le \xi\cdot A(s,x)\xi\le (1+\eps)|\xi|^2
 \qquad(\xi\in\R^d).
\end{equation}
For any measurable symmetric $A$ satisfying \eqref{elliptic}, the problems
\begin{equation}\label{lin}
 m_s=\la m,\quad m(0)=m_0,\qquad
 w_s=-\la w,\quad w(T)=a
\end{equation}
have unique solutions in $\W_T$ for $m_0,a\in H$. They preserve bounds by constants. We give the construction and comparison argument in Section~\ref{linearexist}.

\section{The estimate for the speed}\label{estsec}
To bound the distance traveled by $u$, we need an integrable estimate for $\|z(s)\|_1$. We first compare the constraint violation $r(q)$ with a solution of a linear equation. We then pair $z$ with a solution of the backward equation for the same coefficients.

Use $u,q,z,A$ from Proposition~\ref{propflow} and take $m_0=r(\nabla F)$ in \eqref{lin}. Define $M_0=\int m_0\dd\ga$. Since $F$ has bounded gradient, $0\le m_0\le \sup_x|\nabla F(x)|$. The same bounds hold for $m$. Testing with the constant $1$ in \eqref{op} gives $\overline{m(s)}=M_0$ for all $s$.

\begin{lem}\label{comparison}
For every $s\in[0,T]$, almost everywhere in $x$,
\begin{equation}\label{dom}
 e^s r(q(s,x))\le m(s,x).
\end{equation}
\end{lem}
\begin{proof}
For $\eta>0$ put
\[
 R_\eta(p)=\sqrt{r(p)^2+\eta^2},\quad
 P_\eta(p)=\nabla R_\eta(p)=\frac{D(p)}{R_\eta(p)},\quad
 C_\eta(p)=\frac{B(p)}{R_\eta(p)}
               -\frac{D(p)D(p)^\top}{R_\eta(p)^3}.
\]
The map $P_\eta$ is bounded in norm by one and Lipschitz since $D$ is $1$-Lipschitz and $v\mapsto v/\sqrt{|v|^2+\eta^2}$ has derivative bounded by $1/\eta$. By \eqref{chainid} and the product rule on lines,
$\partial_j[P_\eta(q)]=C_\eta(q)\partial_j q$ almost everywhere. By \eqref{bd},
\[
 R_\eta(p)^3\,\xi\cdot C_\eta(p)\xi
 = R_\eta(p)^2|B(p)\xi|^2-(D(p)\cdot B(p)\xi)^2
 \ge\eta^2|B(p)\xi|^2 .
\]

At almost every time, test the $i$th equation for $q$ in \eqref{two} by $\psi P_{\eta,i}(q)$, where $0\le\psi\in V\cap L^\infty(\ga)$. These are admissible tests by the boundedness and derivative bounds just given. Since $q_s\in L^2_T H^d$, we have $\partial_s R_\eta(q)=P_\eta(q)\cdot q_s$ in $L^2_T H$. Summing the tested equations gives
\begin{align}
 \ip{(\partial_s-\la)R_\eta(q)}{\psi}
 &=-\av{\psi\, P_\eta(q)\cdot b(q)}
    -\av{\psi\sum_{i,j=1}^d C_{\eta,ij}(q)\,
                 \nabla q_i\cdot A\nabla q_j} .\label{contract}
\end{align}
Indeed the terms containing $\nabla\psi$ give $\ip{\la R_\eta(q)}{\psi}$ on the right before rearrangement. For $H_{ij}=\nabla q_i\cdot A\nabla q_j$ and $\xi\in\R^d$ we have
$\xi^\top H\xi=(\sum_i\xi_i\nabla q_i)\cdot A(\sum_j\xi_j\nabla q_j)\ge0$
by \eqref{elliptic}. Diagonalizing $C_\eta(q)$ with orthonormal eigenvectors $e_l$ and eigenvalues $\lambda_l\ge0$ now gives $\sum_{ij}C_{\eta,ij}(q) H_{ij}=\sum_l\lambda_l e_l^\top H e_l\ge0$. Moreover, \eqref{projection} gives
\[
 P_\eta(q)\cdot b(q)\ge r(q)^2/R_\eta(q)
 =R_\eta(q)-\eta^2/R_\eta(q)\ge R_\eta(q)-\eta .
\]
Thus $y=e^s(R_\eta(q)-\eta)$ belongs to $\W_T$ and satisfies
$\ip{y_s-\la y}{\psi}\le0$. The inequality extends to all nonnegative $\psi\in V$ by taking $\min\{\psi,k\}$ and letting $k\to\infty$ in $V$. Only the left side of the inequality is needed in this passage. The terms containing the matrix $C_\eta$ were already discarded.

At $s=0$ we have $y(0)\le r(\nabla F)=m_0$. Comparison as proved in Section~\ref{linearexist} gives $y(s)\le m(s)$ for all $s$. Sending $\eta\downarrow0$ along a sequence proves \eqref{dom}.
\end{proof}

\begin{lem}\label{speed}
For $0<t\le T$,
\begin{equation}\label{speedbound}
 \sqrt{e^{2t}-1}\,\|z(t)\|_1
 \le\sqrt{2/\pi}\,M_0+2e^t\sqrt{\eps}\,\|\nabla F\|_2 .
\end{equation}
\end{lem}
\begin{proof}
Fix $t$ and take a terminal test $a\in H$ with $\delta\le a\le1-\delta$, for some $0<\delta<1/2$. Solve the backward problem in \eqref{lin} on $[0,t]$ with $w(t)=a$. Then $\delta\le w\le1-\delta$. By \eqref{timerule}, \eqref{op} and \eqref{two}, the function $s\mapsto(z(s),w(s))$ has derivative zero. Hence for almost every $s\in(0,t)$, \eqref{flow} gives
\begin{equation}\label{pairing}
 \lambda:=(z(t),a)=(z(s),w(s))
 =-\av{D(q)\cdot\nabla w}-\eps\av{q\cdot\nabla w}.
\end{equation}

To estimate the first integral in \eqref{pairing}, define
\begin{equation}\label{profile}
 I(v)=\varphi(\Phi^{-1}(v))\quad(0<v<1),\qquad
 J(s)=\av{m(s) I(w(s))},\qquad
 \Gamma=\nabla w\cdot A\nabla w .
\end{equation}
The profile $I$ is the one used in the Gaussian semigroup argument of Bakry and Ledoux \cite[(1.5)--(1.7)]{BL}. Here $I'(v)=-\Phi^{-1}(v)$ and $I''(v)=-1/I(v)$. The use of the forward solution $m$ in \eqref{profile} permits a time-dependent matrix $A$. In fact,
\begin{align}
 J'(s)
 &=\ip{m_s}{I(w)}+\ip{w_s}{m I'(w)} \notag\\
 &=-\av{I'(w)\nabla w\cdot A\nabla m}
   +\av{\nabla(m I'(w))\cdot A\nabla w} \notag\\
 &=-\av{\frac{m\Gamma}{I(w)}} .\label{dissipation}
\end{align}
In the last equality the two mixed terms cancel by symmetry of $A$.

We justify the first line for weak solutions. On compact subintervals of $(0,t)$ mollify $m,w$ in time by a nonnegative smooth kernel of integral one and support shrinking to zero. Denote the resulting functions by $m_h,w_h$. They satisfy the same pointwise bounds, converge in $L^2$ in time with values in $V$, and their derivatives converge in $L^2$ with values in $V^*$. We have, in the same $L^2$ space with values in $V$,
\[
 I(w_h)\longrightarrow I(w),\qquad
 m_h I'(w_h)\longrightarrow m I'(w).
\]
For the gradients this follows by expanding
$\nabla(m_h I'(w_h))= I'(w_h)\nabla m_h+m_h I''(w_h)\nabla w_h$
and $\nabla I(w_h)=I'(w_h)\nabla w_h$. The coefficients are uniformly bounded and converge in measure, while the gradients converge strongly in $L^2$. Thus the ordinary product rule for the mollifications passes to the limit in distributions. The right side of \eqref{dissipation} belongs to $L^1(0,t)$ by \eqref{elliptic} and the bounds on $m,w$. Continuity in $H$ of $m,w$ gives continuity of $J$ up to the endpoints. This proves absolute continuity on $[0,t]$ and \eqref{dissipation}.

By \eqref{bd} and \eqref{qz},
$|D(q)\cdot\nabla w|\le r(q)|B(q)\nabla w|\le r(q)\sqrt\Gamma$.
Consequently \eqref{dom}, Cauchy--Schwarz and \eqref{dissipation} yield
\begin{align}
 e^s\abs{\av{D(q)\cdot\nabla w}}
 &\le\av{m\sqrt{\Gamma}}\notag\\
 &\le\left(\av{m I(w)}\right)^{1/2}
       \left(\av{\frac{m\Gamma}{I(w)}}\right)^{1/2}
 =\sqrt{-J(s)J'(s)} .\label{central}
\end{align}
After squaring and integrating in $s$ from $0$ to $t$, the right side contributes
$(J(0)^2-J(t)^2)/2\le J(0)^2/2$.

For the second integral in \eqref{pairing}, use \eqref{timerule} with $w$ in both slots to obtain
\[
 2\int_0^t\av{\Gamma}\dd s=\|a\|_2^2-\|w(0)\|_2^2\le1 .
\]
By \eqref{bounds}, \eqref{elliptic} and Cauchy--Schwarz,
\begin{equation}\label{error}
 \int_0^t e^{2s}\abs{\eps\av{q\cdot\nabla w}}^2\dd s
 \le \eps e^{2t}\|\nabla F\|_2^2\int_0^t\av{\Gamma}\dd s
 \le \tfrac12\eps e^{2t}\|\nabla F\|_2^2 .
\end{equation}
Multiply \eqref{pairing} by $e^s$ and take the $L^2(0,t)$ norm. Since $\int_0^t e^{2s}\dd s=(e^{2t}-1)/2$, the triangle inequality with \eqref{central} and \eqref{error} gives
\[
 |\lambda|\sqrt{e^{2t}-1}\le J(0)+e^t\sqrt{\eps}\,\|\nabla F\|_2 .
\]
Now $J(0)\le M_0/\sqrt{2\pi}$ by \eqref{profile}. Take $a=\delta+(1-2\delta)\one_{\{z(t)>0\}}$. The zero mean in \eqref{bounds} implies $\lambda=(1-2\delta)\|z(t)\|_1/2$. Sending $\delta\downarrow0$ gives \eqref{speedbound}.
\end{proof}

\section{Passing to the gradient constraint}\label{limits}
\begin{proof}[Proof of the upper bound in Theorem~\ref{gaussian}]
We begin with the restrictions on $F,K$ imposed in Section~\ref{flowsec}. For a fixed $\eps$ and $T$,
$u(T)-F=\int_0^Tz(t)\dd t$ in $H$. The two integrals in \eqref{speedbound} are
\[
 \int_0^T\frac{\dd t}{\sqrt{e^{2t}-1}}=\arccos(e^{-T}),\qquad
 \int_0^T\frac{e^t\dd t}{\sqrt{e^{2t}-1}}
  =\log(e^T+\sqrt{e^{2T}-1})\le T+\log 2.
\]
For each integer $N\ge1$ solve \eqref{flow} up to $T=N$ with $\eps=e^{-2N}$ fixed for that entire solution, and denote its endpoint by $U_N$. Integrating \eqref{speedbound}, and using \eqref{dom} at $s=N$, gives
\begin{align}
 \|F-U_N\|_1
 &\le \sqrt{2/\pi}\,M_0\arccos(e^{-N})
        +2e^{-N}(N+\log 2)\|\nabla F\|_2,\label{endpoint}\\
 \av{r_K(\nabla U_N)}&\le e^{-N} M_0 .\label{defect}
\end{align}
By \eqref{bounds} and the Gaussian Poincar\'e inequality \eqref{poincare} below,
$\bar U_N=\bar F$ and $\|U_N-\bar F\|_2\le\|\nabla U_N\|_2\le\|\nabla F\|_2$.
Pass to a weakly convergent subsequence in $V$ with limit $G$. For later use, the two maps
\[
 v\longmapsto \|F-v\|_1,\qquad
 v\longmapsto \mathcal E_K(v):=\av{r_K(\nabla v)}
\]
are convex and continuous on $V$, hence weakly lower semicontinuous. Indeed $r_K$ is convex by taking convex combinations of competitors, and $|\mathcal E_K(v)-\mathcal E_K(v')|\le\|\nabla(v-v')\|_2$. Thus \eqref{defect} gives $\nabla G\in K$ almost everywhere by closedness, and \eqref{endpoint} gives \eqref{gaussineq} since $\sqrt{2/\pi}\,(\pi/2)=\sqrt{\pi/2}$. We also have $\bar G=\bar F$ and $\|\nabla G\|_2\le\|\nabla F\|_2$.

For general $F\in V$ and the same $K$, take $F_j\in\cct(\R^d)$ converging in $V$. The corresponding $G_j$ have bounded means and gradients, hence are bounded in $V$. Apply the same weak limit argument, using
$\|F-G_j\|_1\le\|F-F_j\|_1+\sqrt{\pi/2}\,\mathcal E_K(F_j)$.
The gradient norm bound persists. Next, for arbitrary closed convex $K\ni0$ take a dense sequence $(a_j)$ in $K$ and set $K_j=\operatorname{conv}\{0,a_1,\ldots,a_j\}$. Then $r_{K_j}(p)\downarrow r_K(p)$ and $r_{K_j}(p)\le|p|$. Dominated convergence gives $\mathcal E_{K_j}(F)\to\mathcal E_K(F)$. The solutions for $K_j$ are uniformly bounded in $V$ and already satisfy the constraint for $K$, so a weak limit suffices again.

Finally choose any $a\in K$ and apply the result to $F_a(x)=F(x)-a\cdot x$ and $K-a=\{y-a:y\in K\}$. We have $r_{K-a}(\nabla F_a)=r_K(\nabla F)$. Adding $a\cdot x$ back to the approximant proves the result. Section~\ref{transfer} established optimality.
\end{proof}

\subsection{Other powers and the sharp Gaussian square bound}
\begin{prop}\label{lpext}
Let $1<p<\infty$ and, in Theorem~\ref{gaussian}, also assume $F,\nabla F\in L^p(\ga)$. For this $p$ one may choose $G$ satisfying both \eqref{gaussineq} and
\begin{equation}\label{plimits}
 \|F-G\|_p\le C_p\|r_K(\nabla F)\|_p,\quad
 C_p=\begin{cases}
 \pi/2,&1<p<2,\\
 1,&p=2,\\
 (\pi/2)\sqrt{2/(p'(p'-1))},&2<p<\infty,\qquad p'=p/(p-1).
 \end{cases}
\end{equation}
The constant in \eqref{plimits} for $p=2$ is optimal for each nonempty closed convex $K\subsetneq\R^d$. Consequently every Lipschitz $f$ on $Q$ satisfies
\begin{equation}\label{cubelpp}
 d_p(f)\le C_p(2\pi)^{-1/2}\,\bigg(\int_Q|\nabla^- f|^p\dd x\bigg)^{1/p}.
\end{equation}
The sharp cube constant for $p=2$ is $1/\pi$, as proved in Section~\ref{blockssec}.
\end{prop}
\begin{proof}
Work first under the restrictions of Section~\ref{flowsec}. Write $r_0=r_K(\nabla F)$ and denote by $S_s g$ the forward solution at time $s$ of \eqref{lin} with initial data $g$, for the fixed matrix $A$ in \eqref{qz}. It is linear, positive, preserves $1$ and preserves integrals by \eqref{op} and Section~\ref{linearexist}. Hence for bounded real $g$, $S_s\Psi(g)\ge\Psi(S_sg)$ for every continuous convex $\Psi$ on the real line, by expressing it as a supremum of countably many affine minorants. Taking $\Psi(t)=|t|^a$ and integrating gives $\|S_sg\|_a\le\|g\|_a$ for $1\le a<\infty$. Comparison gives $\|S_sg\|_\infty\le\|g\|_\infty$, where $\|g\|_\infty=\inf\{c\ge0:|g|\le c\ \text{a.e.}\}$. The same facts apply to the backward evolution by time reversal. Write $m=S_s r_0$.

\emph{The square bound.} Set
\[
 E(s)=\tfrac12\big(\|r_K(q(s))\|_2^2+\eps\|q(s)\|_2^2\big).
\]
For $\Phi_\eps(v)=(r_K(v)^2+\eps|v|^2)/2$ the identity $\nabla\Phi_\eps=b$ and the Lipschitz bound for $b$ imply
\[
 |\Phi_\eps(v+h)-\Phi_\eps(v)-b(v)\cdot h|\le(1+\eps)|h|^2/2 .
\]
After integration this gives the chain rule along $q\in H^1_T H^d$ by taking difference quotients. In particular $E$ is absolutely continuous and, since $q_s=\nabla z$, testing \eqref{flow} with $z(s)\in V$ gives
\begin{equation}\label{dissE}
 E'(s)=\av{b(q)\cdot\nabla z}=-\|z(s)\|_2^2
 \quad\text{for a.e. }s.
\end{equation} By \eqref{dom}, contractivity and \eqref{bounds},
$2E(s)\le e^{-2s}\|r_0\|_2^2+\eps\|\nabla F\|_2^2$. Thus
\[
 \|F-u(T)\|_2^2\le \int_0^T e^s\|z(s)\|_2^2\dd s
 \le E(0)+\int_0^T e^s E(s)\dd s
 \le \|r_0\|_2^2+\tfrac12\eps e^T\|\nabla F\|_2^2 ,
\]
by Cauchy--Schwarz with $\int_0^T e^{-s}\dd s\le1$ and integration by parts. This suffices along $\eps=e^{-2T}$. For sharpness take $F(x)=(a+n)\cdot x$ using the support point and normal from Section~\ref{transfer}. Then $r_K(\nabla F)=1$ and every admissible $G$ satisfies
\[
 \|F-G\|_2\ge\av{(F-G)(n\cdot x)}
 =\av{(\nabla F-\nabla G)\cdot n}\ge 1
\]
by Gaussian integration by parts. The function $G(x)=a\cdot x$ attains equality.

\emph{The other powers.} Fix $t$ and solve the backward equation with bounded real terminal value $a$. Put $p'=p/(p-1)$ and use $\Gamma$ from \eqref{profile}. We will bound
\[
 J_t=\int_0^t\left(\av{m\sqrt\Gamma}\right)^2\dd s .
\]
First let $1<p<2$. Put $n=S_s(r_0^{2-p})$ and $l=S_s(r_0^p)$. Positivity applied to $(r_0^{p/2}-c r_0^{1-p/2})^2$ for rational $c$ gives $m^2\le nl$. As in \eqref{dissipation}, with $n$ in place of $m$ and $v^2$ in place of $I(v)$,
\[
 2\int_0^t\av{n\Gamma}\dd s
 =\av{n(t)a^2}-\av{n(0)w(0)^2}
 \le\|r_0\|_p^{2-p}\|a\|_{p'}^2.
\]
Here the H\"older exponents are $p/(2-p)$ and $p'/2$. The time mollification proof applies since $w,n$ are bounded. Cauchy--Schwarz and preservation of the integral of $l$ give $J_t\le\|r_0\|_p^p\int_0^t\av{n\Gamma}\dd s$.

Now let $p>2$ and put $r=p'\in(1,2)$. For $\delta>0$ the function $\Psi(v)=(v^2+\delta^2)^{r/2}$ satisfies $\Psi''(v)\ge r(r-1)(v^2+\delta^2)^{(r-2)/2}$. The same time mollification argument with forward solution $1$ gives
\[
 r(r-1)\int_0^t\av{(w^2+\delta^2)^{(r-2)/2}\Gamma}\dd s
 \le\av{\Psi(a)}-\av{\Psi(w(0))}\le\av{\Psi(a)} .
\]
The complementary factor in Cauchy--Schwarz is bounded by
\[
 \av{m^2(w^2+\delta^2)^{(2-r)/2}}
 \le\|r_0\|_p^2(\|a\|_r+\delta)^{2-r}
\]
by H\"older with $2/p+(2-r)/r=1$ and contractivity. Multiplying and letting $\delta\downarrow0$ yields $J_t\le\|r_0\|_p^2\|a\|_r^2/(r(r-1))$.

In either case \eqref{dom} and \eqref{bd} give $e^s|\av{D(q)\cdot\nabla w}|\le\av{m\sqrt\Gamma}$. For this general terminal value, testing the backward equation with $w$ gives $2\int_0^t\av{\Gamma}\dd s\le\|a\|_2^2$. Thus the last bound in \eqref{error} becomes $\eps e^{2t}\|\nabla F\|_2^2\|a\|_2^2/2$. Taking the time norm in \eqref{pairing} gives
\[
 \sqrt{e^{2t}-1}\, |(z(t),a)|
 \le \sqrt{2J_t}+e^t\sqrt{\eps}\,\|\nabla F\|_2\|a\|_2 .
\]
Integrate with $a$ fixed as in \eqref{endpoint} and take the same weak subsequence with $\eps=e^{-2T}$. The term involving $\|a\|_2$ vanishes for each fixed bounded test. This gives $|(F-G,a)|\le C_p\|r_0\|_p\|a\|_{p'}$. Taking the supremum over bounded $\|a\|_{p'}\le1$ gives \eqref{plimits}, as is also seen by testing against normalized truncations of $\operatorname{sgn}(F-G)|F-G|^{p-1}$.

For general $F$ take compactly supported smooth approximations converging together with their gradients in both $L^2$ and $L^p$. They are obtained by multiplying by smooth cutoffs equal to one on balls of increasing radii with uniformly bounded gradients, then mollifying on compact sets where the Gaussian density is bounded above and below by positive constants. The Lipschitz bound for $r_K$ gives convergence of the right sides. All weak limits on the left can be tested against fixed bounded functions as above. For the increasing polytopes use $r_{K_j}(\nabla F)^p\le|\nabla F|^p$ after the same affine shift as before. Finally apply \eqref{transport} and the bounded approximations of Section~\ref{transfer} in $L^p$ to obtain \eqref{cubelpp}.
\end{proof}

\subsection{Strictness and a quantitative deficit}\label{deficitsec}
For a nonnegative $w\in L^2$ on a probability space set
\[
 m(w)=\int w,\qquad s(w)=\left(\int w^2\right)^{1/2},\qquad
 B(w)=\frac{s(w)}{m(w)}\quad\text{if }m(w)>0.
\]
The measure will be $\ga$ or uniform measure on $Q$. With $w=r_K(\nabla F)$ of positive mean, one can strengthen \eqref{gaussineq} to
\begin{equation}\label{defgauss}
 \|F-G\|_1\le m(w)\left(\sqrt{\pi/2}
                   -\frac1{e\sqrt{2\pi}}e^{-\pi B(w)^2/4}\right).
\end{equation}
For $w=|\nabla^- f|$ of positive mean on the cube this gives
\begin{equation}\label{defcube}
            d_1(f)\le\frac{m(w)}2\left(1-\frac1{\pi e}e^{-\pi B(w)^2/4}\right).
\end{equation}
In particular, any sequence approaching either optimal ratio must have $B(w)\to\infty$. We do not assert that the deficit terms have optimal order.

\begin{proof}
Start with smooth compactly supported $F$ and a polytope $K$ containing zero. Write $M_0=m(w)>0$ and $S=s(w)$. Let $T$ tend to infinity through the positive integers with $\eps=e^{-2T}$ as in \eqref{endpoint}. For $0<t\le T$ write
\[
 a_T(t)=\|z(t)\|_1,\qquad A(t)=\frac{\sqrt{2/\pi}\,M_0}{\sqrt{e^{2t}-1}},
 \qquad A_T(t)=A(t)+\frac{2e^t\sqrt{\eps}\,\|\nabla F\|_2}{\sqrt{e^{2t}-1}} .
\]
Lemma~\ref{speed} gives $0\le a_T\le A_T$. The envelope $A_T$ is decreasing and
$\int_0^T A_T(t)\dd t\to\sqrt{\pi/2}\,M_0$ by the computations preceding \eqref{endpoint}. In contrast to $A$, the speed has a bounded square integral, since the energy identity \eqref{dissE} gives
\[
 \int_0^T a_T^2\dd t\le \int_0^T\|z(t)\|_2^2\dd t
              \le (S^2+\eps\|\nabla F\|_2^2)/2.
\]
Choose $q>0$ by $1-e^{-2q}=\exp(-2-\pi S^2/(2M_0^2))$. Then
\[
 \int_q^\infty A^2\dd t=-\frac{M_0^2}{\pi}\log(1-e^{-2q})
                  =\frac{S^2}2+\frac{2M_0^2}{\pi}.
\]
For $T>q$, factor the difference of squares on $[q,T]$ to get
\[
 \int_0^T(A_T-a_T)\dd t
 \ge\frac{\int_q^T A^2\dd t-(S^2+\eps\|\nabla F\|_2^2)/2}{2 A_T(q)} .
\]
The lower bound tends to $M_0^2/(\pi A(q))=M_0\sqrt{e^{2q}-1}/\sqrt{2\pi}$, which is at least $M_0\exp(-1-\pi S^2/(4M_0^2))/\sqrt{2\pi}$. Use $\|F-u(T)\|_1\le\int_0^T a_T\dd t$ and the same weak limit as for \eqref{endpoint}. This proves \eqref{defgauss}. The approximation in Section~\ref{limits} applies because the residuals converge in $L^2$ by the Lipschitz bound for $r_K$ when approximating $F$, and by domination when approximating $K$ after translation. The right side extends continuously by zero at $M_0=0$.

Finally the right side of \eqref{defgauss} is nondecreasing in both $M_0$ and $S$. For $S$ this is immediate, and for $M_0$ differentiate and use $(1+2v)e^{-v}\le 2$ for $v=\pi S^2/(4M_0^2)\ge0$. Apply \eqref{transport} to bound both Gaussian norms by the corresponding cube norms divided by $\sqrt{2\pi}$. The passage to monotone functions in Section~\ref{transfer} gives \eqref{defcube}.
\end{proof}

\section{Construction of the weak solutions}\label{existence}
We supply the analytic details of Proposition~\ref{propflow} and \eqref{lin}. Throughout this section $\eps>0$ and $T<\infty$ are fixed, with $F,K$ as in Section~\ref{flowsec}.

\subsection{Hermite projections}
For a multi-index $\alpha=(\alpha_1,\ldots,\alpha_d)$ of nonnegative integers let $|\alpha|=\sum_j\alpha_j$, $\alpha!=\prod_j\alpha_j!$ and $t^\alpha=\prod_jt_j^{\alpha_j}$. Define the normalized Hermite polynomials $h_\alpha$ by
\begin{equation}\label{generate}
 e^{t\cdot x-|t|^2/2}
 =\sum_{\alpha} h_\alpha(x)t^\alpha/\sqrt{\alpha!}
 \qquad (t\in\R^d).
\end{equation}
They form an orthonormal basis of $H$. Indeed integrating the product of two generating functions with parameters $t,v$ gives $e^{t\cdot v}$, and comparing coefficients proves orthonormality. The leading terms $x^\alpha/\sqrt{\alpha!}$ show that their span contains every polynomial. If $g\in H$ is orthogonal to the polynomials, the finite signed measure $g\dd\ga$ has zero Fourier transform by expanding $e^{i\xi\cdot x}$ in powers of $\xi\cdot x$. The expansion is dominated after multiplication by $|g|$ by $|g(x)|e^{|\xi||x|}$, integrable by Cauchy--Schwarz. To see that this implies $g=0$, write $\mu=g\dd\ga$ and $\widehat\mu(\xi)=\int e^{-\mathrm i\xi\cdot x}\dd\mu(x)$, where $\mathrm i^2=-1$. The Gaussian integral and Fubini give, for $a>0$,
\[
 \int(2\pi a)^{-d/2}e^{-|x-y|^2/(2a)}\dd\mu(y)
 =(2\pi)^{-d}\int e^{\mathrm i\xi\cdot x-a|\xi|^2/2}\widehat\mu(\xi)\dd\xi=0 .
\]
Testing against a continuous compactly supported function and letting $a\downarrow0$ gives zero integral of that function against $\mu$, by dominated convergence. Hence $\mu=0$.

Let $e_j$ be the $j$th coordinate vector. Gaussian integration by parts and \eqref{generate} give
\begin{equation}\label{hermite}
 \partial_j h_\alpha=\sqrt{\alpha_j}\,h_{\alpha-e_j},\qquad
 \partial_j^*h_\alpha=(x_j-\partial_j)h_\alpha
     =\sqrt{\alpha_j+1}\,h_{\alpha+e_j},
\end{equation}
with a zero term understood when $\alpha_j=0$ in the first identity. For $v\in V$,
$(\partial_j v,h_\alpha)=(v,\partial_j^*h_\alpha)$ by smooth compactly supported approximation of $v$ in $V$. Applying Parseval to the derivatives gives
\begin{equation}\label{sob}
 \|\nabla v\|_2^2=\sum_\alpha|\alpha|\,|(v,h_\alpha)|^2,\qquad
 \|\nabla^2 v\|_2^2=\sum_\alpha|\alpha|(|\alpha|-1)|(v,h_\alpha)|^2 ,
\end{equation}
where the second identity assumes $v\in W^{2,2}(\ga)=\{v\in V:\partial_j v\in V\ \forall j\}$ and $\nabla^2v=(\partial_i\partial_j v)_{ij}$.

For integers $n\ge0$ put $E_n=\operatorname{span}\{h_\alpha:|\alpha|\le n\}$ and $P_nv=\sum_{|\alpha|\le n}(v,h_\alpha)h_\alpha$. Equations \eqref{sob} give contractivity and strong convergence of $P_n$ on $V$ and $W^{2,2}(\ga)$, as well as
\begin{equation}\label{poincare}
 \|v-\bar v\|_2^2\le\|\nabla v\|_2^2,\qquad
 \|v-P_n v\|_2^2\le (n+1)^{-1}\|\nabla v\|_2^2 .
\end{equation}
For $\ell\in V^*$ define $P_n\ell\in E_n$ by $(P_n\ell,\psi)=\ip{\ell}{P_n\psi}$ for $\psi\in V$. In particular $P_n$ is contractive on $V^*$.

We shall also use, for $v\in V$,
\begin{equation}\label{weight}
 \|x_jv\|_2^2\le2\|v\|_2^2+4\|\partial_jv\|_2^2 .
\end{equation}
For $v\in\cct(\R^d)$, integration by parts gives $\|x_jv\|_2^2=\|v\|_2^2+2(x_jv,\partial_jv)$. Bound the last term by $\frac12\|x_jv\|_2^2+2\|\partial_jv\|_2^2$ and use density. Thus $\Div$ maps $V^d$ continuously into $H$. For $U\in V^d$ the identity
\begin{equation}\label{commute}
 \partial_j\Div U=\Div(\partial_j U)-U_j
\end{equation}
holds in distributions and in $V^*$, with $\ip{\partial_j g}{\psi}=(g,x_j\psi-\partial_j\psi)$ for $g\in H$. This follows by differentiating $\sum_i(\partial_i U_i-x_i U_i)$ and using \eqref{weight} to extend the pairings from compactly supported smooth tests to $V$.

\subsection{Regularity and passage to the limit}
\begin{proof}[Proof of Proposition~\ref{propflow}]
For $n\ge1$ solve the finite system on $E_n$
\begin{equation}\label{galerkin}
 u_n'=P_n\Div b(q_n),\qquad q_n=\nabla u_n,\qquad u_n(0)=P_n F.
\end{equation}
Its right side is globally Lipschitz in the coefficients of $u_n$ since $b$ is Lipschitz and each coefficient on the right is $-\int b(q_n)\cdot\nabla h_\alpha\dd\ga$. Thus $u_n$ is continuously differentiable and $z_n=u_n'$ is Lipschitz on $[0,T]$. Set $A_n=B(q_n)+\eps I_d$.

For $g\in H$, \eqref{hermite} gives $\partial_jP_ng=P_{n-1}\partial_jg$ with the pairing in \eqref{commute}. Each $b(q_n)$ belongs to $V^d$ by Lemma~\ref{chain}, so \eqref{weight} allows this identity with $g=\Div b(q_n)$. By Hessian symmetry,
$\partial_j b(q_n)=A_n\partial_j q_n=A_n\nabla q_{n,j}$.
Equation \eqref{commute} now yields
\begin{equation}\label{qfinite}
 (q_{n,j})'=P_{n-1}\big(L_{A_n}q_{n,j}-b_j(q_n)\big).
\end{equation}
For the time derivative, \eqref{chainid} gives $\partial_s b(q_n)=A_n\nabla z_n$ in $L^2_T H^d$, since $q_n'=\nabla z_n$ and $A_n$ is bounded. Differentiating the coefficient equations in \eqref{galerkin} in time therefore gives
\begin{equation}\label{zfinite}
 z_n'=P_nL_{A_n}z_n\quad\text{for almost every time}.
\end{equation}

Test \eqref{qfinite} by $q_{n,j}\in E_{n-1}$ and sum over $j$. Test \eqref{zfinite} by $z_n\in E_n$. By \eqref{elliptic} for $A_n$ and $q_n\cdot b(q_n)\ge0$ from \eqref{projection}, for every $0\le t\le T$,
\begin{align}
 \|q_n(t)\|_2^2+2\eps\int_0^t\|\nabla q_n\|_2^2\dd s
   &\le \|\nabla F\|_2^2,\label{qenergy}\\
 \|z_n(t)\|_2^2+2\eps\int_0^t\|\nabla z_n\|_2^2\dd s
   &\le \|z_n(0)\|_2^2.\label{zenergy}
\end{align}
The right side of \eqref{zenergy} is bounded independently of $n$. In fact \eqref{weight}, $b(0)=0$, Lemma~\ref{chain} and \eqref{sob} give
\[
 \|z_n(0)\|_2\le\|\Div b(\nabla P_n F)\|_2
 \le C_d\big(\|\nabla F\|_2+\|\nabla^2 F\|_2\big),
\]
where $C_d$ is a finite constant depending only on $d$ since $1+\eps\le2$.

Now $z_n$ is bounded in $L^2_T V$ by \eqref{zenergy}, and $u_n=P_nF+\int_0^s z_n(t)\dd t$ is bounded in $H^1_T V$. Also $q_n$ is bounded in $L^2_T V^d\cap H^1_T H^d$ by \eqref{qenergy} and $q_n'=\nabla z_n$. After extraction we have weak convergence in these spaces to $z=u_s,u,q=\nabla u$, respectively, and $u(0)=F$ by the trace in $H^1_T V$. In particular $q(0)=\nabla F$.

We need strong convergence of $q_n$ in order to pass the nonlinear flux $b(q_n)$ to the limit. For fixed $k$, each coefficient of $P_k q_n$ is bounded in $H^1(0,T)$ and hence precompact in $L^2(0,T)$. Indeed each such coefficient $c$ satisfies $|c(t)-c(s)|\le |t-s|^{1/2}\|c'\|_{L^2(0,T)}$, giving equicontinuity and, with the $L^2$ bound, uniform boundedness. The squared $L^2_T H^d$ norm of $q_n-P_kq_n$ is bounded by $(k+1)^{-1}\int_0^T\|\nabla q_n\|_2^2\dd s$ by \eqref{poincare}. Taking a diagonal subsequence and then $k\to\infty$ gives $q_n\to q$ strongly in $L^2_T H^d$. The inequality $\|b(q_n)-b(q)\|_{L^2_T H^d}\le (1+\eps)\|q_n-q\|_{L^2_T H^d}$ then gives strong convergence of the flux. Testing \eqref{galerkin} against any fixed polynomial and a smooth function of time and passing to the limit gives $z=\Div b(q)$ in $L^2_T V^*$, by density of polynomials in $V$.

We now differentiate this limiting equation. On compact subsets of $(0,T)\times\R^d$ the bounds for $q$ give ordinary local $W^{1,2}$ regularity in all variables. Lemma~\ref{chain} gives
\[
 b(q)\in L^2_T V^d\cap H^1_T H^d,\quad
 \partial_j b(q)=A\nabla q_j,\qquad
 \partial_s b(q)=Aq_s=A\nabla z .
\]
By \eqref{commute}, $(q_j)_s=\partial_j z=\la q_j-b_j(q)$. Differentiation in time commutes with the bounded operator $\Div:H^d\to V^*$, giving $z_s=\la z\in L^2_T V^*$. This proves \eqref{two} without passing to any limit of $B(q_n)$.

Equation \eqref{qenergy} and weak convergence at each time in $H^d$ by the continuous evaluation map on $H^1_T H^d$ give the gradient bound in \eqref{bounds}. Testing \eqref{flow} with $1$ gives the two mean identities, using continuity of $z$ in $H$ from \eqref{timerule}. Finally, for two solutions $u,\tilde u$ with the same initial data, \eqref{firm} implies
\[
 \tfrac12\frac{d}{ds}\|u-\tilde u\|_2^2
 =-\av{(\nabla u-\nabla\tilde u)\cdot(b(\nabla u)-b(\nabla\tilde u))}\le0 .
\]
This proves uniqueness.
\end{proof}

\subsection{Linear equations and comparison}\label{linearexist}
Let $A$ be any measurable symmetric matrix field satisfying \eqref{elliptic}. For $v_0\in H$, solve the finite system $v_n'=P_n\la v_n$, $v_n(0)=P_n v_0$ on $E_n$. The coefficient matrix has bounded measurable entries by \eqref{op}. In coefficient form the equation on $[a,b]$ reads $c(t)=c(a)+\int_a^t C(s)c(s)\dd s$ with $C_{\alpha\beta}(s)=-\av{\nabla h_\alpha\cdot A(s)\nabla h_\beta}$. The right side has Lipschitz constant at most $(b-a)\sup_s|C(s)|$ in the uniform norm. When this is less than one, successive iterates converge by a geometric series to a unique continuous solution, which is absolutely continuous by the integral formula. Finitely many such intervals cover $[0,T]$. Testing by $v_n$ and using contractivity of $P_n$ on $V$ yields
\[
 \|v_n(t)\|_2^2+2\eps\int_0^t\|\nabla v_n\|_2^2\dd s\le\|v_0\|_2^2,\qquad
 \|v_n'(s)\|_{V^*}\le(1+\eps)\|\nabla v_n(s)\|_2 .
\]
Take a weakly convergent subsequence in $\W_T$. Since $A$ is fixed, passage to the limit with polynomial tests as above gives $v_s=\la v$. The trace at zero is $v_0$ by the continuous embedding $\W_T\subset C([0,T];H)$ in \cite[Theorem~6.41]{Hunter} and strong convergence of $P_n v_0$ in $H$. Equation \eqref{timerule} applied to a difference proves uniqueness. For the backward problem use the matrix $A(T-s,x)$ in the forward one and reverse time.

To verify comparison, let $v\in\W_T$ satisfy $v(0)\le0$ and $\ip{v_s-\la v}{\psi}\le0$ for almost every time and all nonnegative $\psi\in V$. The chain rule needed here is
\begin{equation}\label{positive}
 \tfrac12\|v_+(t)\|_2^2-\tfrac12\|v_+(0)\|_2^2
 =\int_0^t\ip{v_s}{v_+}\dd s .
\end{equation}
Indeed mollify $v$ in time on compact subintervals as for \eqref{dissipation}. For the mollifications the identity follows from the scalar function $a\mapsto(a_+)^2/2$, whose derivative is Lipschitz. The positive parts converge strongly in $L^2$ in time with values in $V$. For the gradient, use $\nabla(v_h)_+=\one_{\{v_h>0\}}\nabla v_h$ and the strong convergence of $\nabla v_h$. Along an almost everywhere convergent subsequence the remaining term $(\one_{\{v_h>0\}}-\one_{\{v>0\}})\nabla v$ tends to zero in $L^2$ by dominated convergence, since $\nabla v=0$ almost everywhere on $\{v=0\}$ by locality. This proves the distributional identity. Continuity in $H$ gives \eqref{positive} at all endpoints.

Now use $\psi=v_+(s)$ to bound the right side of \eqref{positive} by
$-\eps\int_0^t\|\nabla v_+\|_2^2\dd s$. Thus $v(t)\le0$ for each $t$. Applying this to differences with constants proves the bounds in \eqref{lin} and applying it to $y-m$ proves the comparison used in Lemma~\ref{comparison}.

\section{Testing in growing dimension}\label{uppersec}
For testing, replace the input $f$ by $f/M$ and continue to denote it by $f$. This scales $d_p(f)$ by $1/M$ because $\mathcal M_p$ is closed under multiplication by every positive scalar. Put $\tau=1/R=\epsilon/M$. Thus $f$ is $1$-Lipschitz and the alternative is $d_p(f)\ge\tau$, where $0<\tau\le1$. We first show how a random sum of selected partial derivatives detects a decrease. We then implement the test by comparing two function values. The finite-difference estimate in Lemma~\ref{square} will also be used for signed directions in Section~\ref{sketchsec}. Write $\E X=\int X\dd\Prob$ for expectation under the sampling law $\Prob$, so $\Prob(E)=\E\one_E$. For $t>0$ we use
\[
 \Prob\{X\ge t\}\le \E X/t\quad(X\ge0),\qquad
 \Prob\{|\overline Y_n-\E Y_1|\ge t\}\le
 \frac{\operatorname{Var}(Y_1)}{n t^2}.
\]
The first follows from $t\one_{\{X\ge t\}}\le X$. In the second, $\overline Y_n=n^{-1}\sum_{i=1}^nY_i$ for independent copies of a square-integrable variable $Y_1$. Apply the first to the squared centered mean and use $\operatorname{Var}(Y)=\E[(Y-\E Y)^2]$.

\subsection{A distribution of subset sizes}
For this subsection take $1\le p\le2$ and set
\begin{equation}\label{weights}
 \mathcal K=\{2^j:j\in\mathbb Z,\ 0\le j\le\lfloor\log_2\sqrt d\rfloor\},\quad
 t_k=k/\sqrt d,\quad
 \omega_k=\frac{t_k}{\max(t_k,\tau)^{2-p}},\quad Z=\sum_{k\in\mathcal K}\omega_k .
\end{equation}
Choose $k$ with probability $\omega_k/Z$, then choose a uniformly random $k$-element subset $S\subseteq\{1,\ldots,d\}$ and let $v_i=\one_{\{i\in S\}}$. Write $v=v(S)$. If $p=1$, the weights below $\tau$ sum to at most $2$, and the number of weights at or above $\tau$ is at most $1+\log_2\min\{\sqrt d,1/\tau\}$. For $p>1$ use $\omega_k\le t_k^{p-1}$ and sum the geometric series. Thus
\begin{equation}\label{weightbound}
 1/2\le Z\le
 \begin{cases}
 3+\log_2\min\{\sqrt d,1/\tau\},&p=1,\\
 (1-2^{1-p})^{-1},&1<p\le2.
 \end{cases}
\end{equation}
The lower bound follows from the largest $k$. The use of subset sums is inspired by \cite[Lemma~3.4]{P24}. The weights in \eqref{weights} are chosen to charge the contribution of each negative entry at a suitable scale.

\begin{lem}\label{detect}
Suppose $u\in\R^d$, $|u|\le1$, $s=|u^-|\ge\tau/2$, and $b=\tau/(4\sqrt d)$. Then
\begin{equation}\label{detecteq}
 \Prob\{u\cdot v\le-b\}\ge\frac{s^p}{2048\sqrt d\,Z}.
\end{equation}
\end{lem}
\begin{proof}
Write $a_i=(u_i)_-$. Discard all $a_i<b$, losing at most $d b^2\le s^2/4$ in squared norm. Assign each retained $i$ to the largest $k\in\mathcal K$ with $4t_k\le a_i$, using $k=1$ if none exists. Let $N_k$ be the number assigned to $k$. In every case $a_i\le 8t_k$ for an assigned index. For $k\ge2$ such an index also has $a_i\ge 4t_k$.

Given $k$ and the inclusion of such an $i$, the mean of $Y=\sum_{j\in S}(u_j)_+$ for $k\ge2$ is at most $(k-1)\sqrt d/(d-1)\le t_k$. Thus with probability at least $1/2$, $Y\le2t_k$, and then $u\cdot v\le-2t_k\le-b$. For $k=1$ inclusion already suffices. With $k$ fixed let $X$ count the assigned indices selected. Then $\mu=\E X=kN_k/d$ and $\E X^2\le\mu+\mu^2$. Indeed for $d\ge2$ the probability of including two specified distinct indices is $k(k-1)/(d(d-1))\le(k/d)^2$, and for $d=1$ there is no pair. For $E=\{u\cdot v\le-b\}$ the preceding bounds give $\E[X\one_E]\ge\mu/2$. By Cauchy--Schwarz,
\[
 \Prob(E\mid k)\ge\frac18\min\{1,kN_k/d\}.
\]
If any $\mu\ge1$, its weight $\omega_k\ge t_k\ge1/\sqrt d$ gives \eqref{detecteq}. Otherwise use $\psi(a)=a^2/\max(a,\tau)^{2-p}$ for $a\ge0$. It is nondecreasing and $\psi(8a)\le64\psi(a)$. Consequently
\[
 \Prob(E)\ge\frac{\sum_k N_k\psi(t_k)}{8\sqrt d\,Z}
 \ge\frac{\sum_{a_i\ge b}a_i^2}{512\sqrt d\,Z\max(s,\tau)^{2-p}}
 \ge\frac{s^p}{2048\sqrt d\,Z}.
\]
\end{proof}

In particular for any $1$-Lipschitz $g$ with $d_p(g)\ge 3\tau/4$, a uniform $x\in Q$ and an independent $v$ as above,
\begin{equation}\label{detectglobal}
 \Prob\{v\cdot\nabla g(x)\le-b\}\ \ge\ q_*:=\frac{\tau^p}{2^{15}\sqrt d\, Z}.
\end{equation}
Indeed Theorem~\ref{cube} for $p=1$ and \eqref{cubelpp} for $1<p\le2$ give $d_p(g)\le\||\nabla^-g|\|_{L^p(Q)}$. The integral of $|\nabla^-g|^p$ on $\{|\nabla^-g|\ge\tau/2\}$ is at least $(3\tau/4)^p-(\tau/2)^p\ge\tau^p/16$. Applying Lemma~\ref{detect} and integrating proves \eqref{detectglobal}. Taking $g=f$ already proves the directional version by independent repetition.

\subsection{From derivatives to pairs of values}
A fixed step need not approximate the directional derivative uniformly over Lipschitz functions. Instead each step will be compared with the gradient of a different smoothing of the input. The tester never evaluates these smoothings.

Extend $f$ to the period-two torus by $\widetilde f(x)=f((\operatorname{dist}(x_i,2\mathbb Z))_{i=1}^d)$, where $\operatorname{dist}(t,2\mathbb Z)=\inf_{m\in\mathbb Z}|t-2m|$. This extension is $1$-Lipschitz. Put
\[
 g_h(x)=\int_{\R^d}\widetilde f(x+hz)\dd\ga(z),\qquad Q_h=[0,1-h]^d,\qquad
 D_h^v f(x)=\frac{f(x+hv)-f(x)}h\quad(x\in Q_h).
\]
The quotient here is for $v\in\{0,1\}^d$. The smoothing $g_h$ is smooth by Gaussian convolution and $1$-Lipschitz by integration. Also
\begin{equation}\label{smootherr}
 |d_p(g_h)-d_p(f)|\le\|g_h-f\|_{L^p(Q)}
       \le \sup_Q|g_h-f|\le h\int_{\R^d}|z|\dd\ga(z)\le h\sqrt d .
\end{equation}

\begin{lem}\label{square}
For $0<h_0<1$ and $h_j=2^{-j}h_0$, $j\ge0$, one has
\begin{equation}\label{squarebound}
 \sum_{j\ge0}\E_v\int_{Q_{h_j}}
 |D_{h_j}^v f(x)-v\cdot\nabla g_{h_j}(x)|^2\dd x\le64 .
\end{equation}
For any fixed $v\in\{-1,0,1\}^d$, replace $Q_h$ by $Q_h^\pm=[h,1-h]^d$, drop the average in $v$, and replace $64$ by $64d^2$. In this version $D_h^v f$ is defined by the same formula on $Q_h^\pm$.
\end{lem}
\begin{proof}
For brevity let
\[
 A_h=h^{-2}\int_Q|f-g_h|^2\dd x,\qquad
 B_h=h^2\int_Q|\nabla^2 g_h|^2\dd x .
\]
For fixed $h$, the integral in \eqref{squarebound} averaged over $v$ is at most $8A_h+2B_h$. Indeed the two endpoints of $D_h^v(f-g_h)$ give a squared integral at most $4A_h$. For the smooth term Taylor's formula gives
\[
 D_h^v g_h(x)-v\cdot\nabla g_h(x)
   =h\int_0^1(1-t)\, v^\top\nabla^2g_h(x+thv)v\dd t .
\]
After Cauchy--Schwarz one can translate each integral in $x$ and enlarge its domain to $Q$ before averaging in $v$. For a fixed matrix $H_0$, separate diagonal and off-diagonal entries of $v^\top H_0v$, conditioning on $k$. The square of the diagonal sum has mean at most $(k^2/d)\sum_i|(H_0)_{ii}|^2$. The off-diagonal sum has second moment at most $k(k-1)\frac{k(k-1)}{d(d-1)}\sum_{i\ne j}|(H_0)_{ij}|^2$, taken as zero when $d=1$. Both coefficients are at most one since $k\le\sqrt d$. Thus the full second moment is at most $2|H_0|^2$, and the factor $\int_0^1(1-t)\dd t=1/2$ in weighted Cauchy--Schwarz suffices for the claimed bound.

It remains to sum $A_h+B_h$. The two integrands are invariant under reflections in each coordinate of the torus, so integration on $Q$ gives their normalized torus integrals. With $\xi=\pi m$, $m\in\mathbb Z^d$, write
\[
 c_m=2^{-d}\int_{[-1,1]^d}\widetilde f(x)e^{-\mathrm i\xi\cdot x}\dd x,
 \qquad \mathrm i^2=-1.
\]
The Fourier coefficients of $g_h$ are $e^{-h^2|\xi|^2/2}c_m$ by the Gaussian characteristic function. Parseval's identity, applied also to the weak derivatives, gives
\[
 A_h+B_h=\sum_{m\ne0}|\xi|^2|c_m|^2
 \left[\frac{(1-e^{-s^2/2})^2}{s^2}+s^2 e^{-s^2}\right]_{s=h|\xi|},
 \qquad \sum_m|\xi|^2|c_m|^2\le1 .
\]
The bracket is bounded by $2\min\{s^2,s^{-2}\}$, using $1-e^{-u}\le u$ and $s^4e^{-s^2}\le1$. For $s_j=2^{-j}s_0$, sum $2s_j^2$ from the first $s_j\le1$ onward and $2s_j^{-2}$ backwards from the last $s_j>1$, if any. Each sum is at most $2/(1-1/4)$, giving a total less than $8$. Hence $\sum_j(A_{h_j}+B_{h_j})\le8$, proving \eqref{squarebound}. For a fixed signed direction the same translations from $Q_h^\pm$ stay in $Q$, and $|v^\top H_0v|^2\le d^2|H_0|^2$ gives the second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{high}]
If $1\le p\le2$, use $b,q_*$ in \eqref{detecteq}--\eqref{detectglobal}. For $p>2$ set $c_p=\max\{1,C_p/\sqrt{2\pi}\}$ and use the distribution in \eqref{weights} with exponent $2$ and proximity $\tau'=\tau/(2c_p)$. Set $b=\tau'/(4\sqrt d)$ and $q_*=(\tau')^p/(2^{15}\sqrt d\, Z)$. For any $1$-Lipschitz $g$ with $d_p(g)\ge3\tau/4$, \eqref{cubelpp} gives $\int_Q|\nabla^-g|^p\dd x\ge(\tau')^p$. On $\{|\nabla^-g|\ge\tau'/2\}$ the integral of $|\nabla^-g|^2$ is at least $(\tau')^p-(\tau'/2)^p$, since $|\nabla^-g|\le1$. Applying Lemma~\ref{detect} at exponent $2$ proves the derivative probability bound $q_*$ also in this case. Thus independent repetition proves the derivative assertion for all $p$.

For value queries take
\[
 h_0=\min\{\tau/(4\sqrt d),q_* /(4d)\},\qquad
 N=\ceil{256/(q_* b^2)},\qquad m=\ceil{2\log(3)/q_*}.
\]
Perform $m$ independent trials, each with the following steps.
\begin{enumerate}
\item Draw $j$ uniformly from $\{0,\ldots,N-1\}$, $x$ uniformly from $Q$ and $v$ by \eqref{weights}, independently. Set $h=2^{-j}h_0$.
\item If $x\notin Q_h$, skip the trial (equivalently, use the pair $(0,0)$ with both points equal to the origin). Otherwise query $f(x)$ and $f(x+hv)$ and record a violation if $f(x)>f(x+hv)$.
\end{enumerate}
Reject if any violation was recorded. Monotone inputs are accepted surely. If $d_p(f)\ge\tau$, every $g_h$ used here satisfies $d_p(g_h)\ge3\tau/4$ by the triangle inequality. The derivative event in \eqref{detectglobal} thus has probability at least $q_*$ even after averaging over $h$. The probability of skipping is at most $dh_0\le q_*/4$. By \eqref{squarebound}, the probability of being in $Q_h$ with error at least $b$ is at most $64/(Nb^2)\le q_*/4$. On the remaining derivative events $D_h^v f<0$. The chance of missing all violations is at most $e^{-m q_*/2}\le1/3$. The bound follows from \eqref{weightbound}. Only the $m$ sampled scales are used, regardless of $N$.
\end{proof}

\paragraph{Precision.}
One can round $h_0$ down to a power of two, quadruple $N$, and use error threshold $b/2$ in the last argument. At each scale set $x^\Delta_i=\Delta\lfloor x_i/\Delta\rfloor$, where $\Delta$ is the largest power of two at most $bh/(8\sqrt d)$. Since $1-h$ is a grid point, the skip decision is unchanged almost surely if one skips at a rounded coordinate $\ge 1-h$. On the retained events the drop before rounding is greater than $bh/2$ and rounding changes it by at most $2\sqrt d\Delta$. This gives dyadic query locations with $O(N+\log(2dR))$ bits per coordinate under exact value comparisons.

\newpage
\section{Using the answers jointly}\label{sketchsec}
To prove Theorem~\ref{joint}, we work with the normalized $1$-Lipschitz input $f$ and threshold $\tau=\epsilon/M$ of Section~\ref{uppersec}. We now allow differences in directions with both signs. At a common point and scale we combine three such differences to estimate a sum of cubes. The sign of this sum detects a negative coordinate if that coordinate dominates the other entries on a random subset as in \eqref{goodevent}.

\paragraph{What the algorithms query.}
A candidate is a triple $(h,x,S)$ consisting of a step, a point and a set of coordinates. Given a direction $v\in\{-1,0,1\}^d$, the actual response at a retained candidate is always
\[
       A_{\rm obs}(v)=D_h^v f(x)=(f(x+hv)-f(x))/h .
\]
The nonadaptive algorithm repeats a sign experiment at every retained candidate and tests the resulting majorities. The adaptive algorithm runs a tournament, estimates the individual coordinates for the winner, and checks one coordinate directly. Neither algorithm computes $g_h$ or its gradient $u=\nabla g_h(x)$. We introduce them to analyze the responses.

Write $r=\max\{2,p\}$. Put $c_p=1$ for $1\le p\le2$ and $c_p=\max\{1,C_p/\sqrt{2\pi}\}$ for $p>2$, where $C_p$ is defined in \eqref{plimits}. Set
\begin{equation}\label{jointparam}
 a=\tau/(2c_p),\qquad b=a^{r/2}/(2\sqrt d),\qquad
 L_d=1+\lfloor\log_2 d\rfloor,\qquad q_0=a^r/(1024 L_d).
\end{equation}
In this section a random sign is uniform on $\{-1,1\}$. Signs within a random sign vector are independent.

\subsection{Choosing a candidate}
Draw $k$ uniformly from $1,2,4,\ldots,2^{L_d-1}$ and $S$ uniformly among the $k$-subsets of $\{1,\ldots,d\}$. For $u\in\R^d$ with $|u|\le1$ call $S$ good if for some $i\in S$,
\begin{equation}\label{goodevent}
             u_i\le-b,\qquad \sum_{j\in S\setminus\{i\}}u_j^2\le u_i^2/16.
\end{equation}
Each $i$ with $u_i\le-b$ is assigned the largest admissible $k\le d u_i^2/128$, using $1$ if none exists. At that size its inclusion probability $k/d$ is at least $u_i^2/256$. Conditional on inclusion, the expected sum in \eqref{goodevent} is zero for $k=1$, and at most $(k-1)/(d-1)\le u_i^2/128$ otherwise. By Markov's inequality the conditional success probability is at least $7/8$. The events that distinct $i$ witness \eqref{goodevent} are disjoint. Hence
\[
             \Prob_S\{S\text{ good}\}\ge\frac{7}{2048L_d}
                      \sum_{i:u_i\le-b}u_i^2 .
\]

Choose a power of two $h_0$ with $\frac12 h_*<h_0\le h_*=\min\{\tau/(4\sqrt d),q_0/(2d)\}$. A candidate consists of $h=2^{-j}h_0$, $x$ uniform on $Q$ and $S$ as just described, independently, with $j$ uniform on $\{0,\ldots,N-1\}$. The number $N$ of possible scales is fixed by \eqref{signedN} before the sampling starts. Set $u=\nabla g_h(x)$ as in Section~\ref{uppersec}. Discard candidates with $x\notin Q_h^\pm$, assigning them a constant bit zero. Suppose $d_p(f)\ge\tau$. By \eqref{smootherr}, $d_p(g_h)\ge3\tau/4$ at every scale. For $1\le p\le2$ the elementary square estimate \eqref{sharp2} gives
\[
 \left(\int_Q|\nabla^-g_h|^2\dd x\right)^{1/2}
   \ge \pi d_2(g_h)\ge \pi d_p(g_h)\ge a .
\]
The middle inequality follows by comparing norms against each monotone competitor on the probability space $Q$. For $p>2$, \eqref{cubelpp} gives $\||\nabla^-g_h|\|_{L^p(Q)}\ge a$, and $|\nabla^-g_h|\le1$. Thus in either case
\begin{equation}\label{negmass}
 \int_Q|\nabla^-g_h|^2\dd x\ge a^r .
\end{equation}
The discarded small coordinates cost at most $db^2=a^r/4$ in the sum of squares. Integrating the subset bound in $x$, the probability before the boundary check is at least $7(3a^r/4)/(2048L_d)\ge2q_0$. Discarding boundary points costs at most $2dh_0\le q_0$. Take $m$ the least power of two at least $\log(40)/q_0$ and generate $m$ independent candidates. If $d_p(f)\ge\tau$, the probability of no retained good candidate is at most $(1-q_0)^m\le e^{-mq_0}\le1/40$.

\subsection{An experiment with three signed sums}
We first analyze a deterministic response function $A$ and later compare it with $A_{\rm obs}$. Suppose a request in any direction $v\in\{-1,0,1\}^d$ at a retained candidate returns a deterministic number $A(v)$ with
\begin{equation}\label{sketcherr}
        |A(v)-u\cdot v|\le\delta,\qquad \delta=b^3/(4096d).
\end{equation}
On a monotone input the analysis of the nonadaptive algorithm will also use $A(e_i)\ge0$ for every $i$. Section~\ref{couplingsec} specifies when this extra condition holds. Define
\[
 W=(b^2+\textstyle\sum_{i\in S}u_i^2)^{1/2},\qquad H_3=\sum_{i\in S}u_i^3 .
\]
Draw independent sign vectors $\sigma,\zeta$ on $S$, extended by zero elsewhere. Put $\theta_i=\sigma_i\zeta_i$. With $X=u\cdot\sigma$, $Y=u\cdot\zeta$, $Z=u\cdot\theta$,
\begin{equation}\label{cubic}
 \E[XYZ]=H_3,\qquad \E X^2=W^2-b^2,\qquad
 \E[(XYZ)^2]\le15W^6,\qquad \E X^4\le3W^4 .
\end{equation}
The first identity in \eqref{cubic} follows since $\E[\sigma_i\zeta_j\theta_l]$ is one for $i=j=l$ in $S$ and zero otherwise. For even moments of a sign sum only terms with all multiplicities even survive. Pairing the indices bounds its fourth and sixth moments by $3W^4$ and $15W^6$, since there are respectively three and fifteen pairings. Although $X,Y,Z$ are dependent, each marginal is a sign sum with the same coefficients. Hence H\"older gives
$\E[X^2Y^2Z^2]\le(\E X^6\,\E Y^6\,\E Z^6)^{1/3}\le15W^6$.

One experiment draws $n_0=2^{18}$ independent triples $(\sigma_j,\zeta_j,\theta_j)$. Compute
\[
 \widehat H=\frac1{n_0}\sum_{j=1}^{n_0}A(\sigma_j)A(\zeta_j)A(\theta_j),
 \qquad \widehat V=b^2+\frac1{n_0}\sum_{j=1}^{n_0}A(\sigma_j)^2 .
\]
Return the bit $\one_{\{\widehat H<-\widehat V^{3/2}/8\}}$.

For exact sums, Chebyshev's inequality bounds the probabilities of errors greater than $W^3/32$ and $W^2/8$ by $15\cdot32^2/2^{18}$ and $3\cdot8^2/2^{18}$. Each exact sum has magnitude at most $\sqrt d$ and each perturbed sum has magnitude at most $2\sqrt d$. Replacing one factor at a time changes a product by at most $3(2\sqrt d)^2\delta\le W^3/32$ in total and a square by at most $4\sqrt d\,\delta\le W^2/8$, using $b\le W$ and $b\le1$. Thus with probability at least $9/10$ we have
\[
          |\widehat H-H_3|\le W^3/16,\qquad
          |\widehat V-W^2|\le W^2/4.
\]
Let $\lambda$ be the probability of output one for a fixed candidate and fixed response function $A$. We have
\begin{equation}\label{gap}
 S\text{ good}\ \Longrightarrow\ \lambda\ge9/10,\qquad
 \min_{i\in S}u_i\ge-W/64\ \Longrightarrow\ \lambda\le1/10 .
\end{equation}
Indeed on a good subset $H_3\le-(1-1/64)|u_i|^3$ and $W^2\le(33/16)u_i^2$, so $H_3\le-W^3/4$. Under the second hypothesis $H_3\ge-W^3/64$. The two asserted decisions follow from $3/16>(5/4)^{3/2}/8$ and $5/64<(3/4)^{3/2}/8$. If $A(e_i)\ge0$ for all $i$, then $u_i\ge-\delta\ge-W/64$.

\subsection{Two ways to use the experiments}
\paragraph{Nonadaptive, two-sided.}
For each retained candidate take the majority of $s$ independent bits, rejecting if any majority is one. Take $s$ the smallest odd integer at least $\log(40m)/\log(\sqrt{10}/2)$. If $\lambda\le1/10$ or $\lambda\ge9/10$, the probability of a wrong majority is bounded by $2^s10^{-s/2}\le1/(40m)$, by a union bound over subsets of the trials. Equation \eqref{gap} and the candidate bound give the result under the stated response conditions. All signed sums can be specified before reading any answers. The cost is $O(m\log(2m))$ requests.

\paragraph{Adaptive, one-sided.}
Arrange the $m$ candidates in a knockout tournament with arbitrary fixed initial order. In round $s=1,\ldots,\log_2m$ pair the remaining candidates and advance the one with larger empirical bit mean in each match, breaking ties by list order. Use $n_s=\lceil20s^2/\eta_s^2\rceil$ fresh experiments per contestant, with $\eta_s=1/(16s^2)$. There are $m/2^{s-1}$ contestants in round $s$, so the total number of experiments is at most $C m\sum_{s\ge1} s^6 2^{-s}=O(m)$ for an absolute $C$.

If there is a retained good candidate, start with the first such candidate and in each round follow the winner of its current match. Conditional on the candidates and the past, the probability that either of the two empirical means in that match misses its mean by more than $\eta_s$ is at most $1/(40s^2)$ by the variance bound $1/4$ for one bit. If the estimates are accurate, the winner's true mean is at least the tracked contestant's mean minus $2\eta_s$. Since $\sum_{s\ge1}s^{-2}\le1+\int_1^\infty t^{-2}\dd t=2$, the final winner has mean at least $9/10-2\sum_s\eta_s>1/2$ except with probability at most $1/20$. This bound follows one match per round, regardless of the number of other matches. By \eqref{gap} it is retained and some coordinate in its subset satisfies $u_i<-W/64$.

For a retained winner, estimate all its coordinates in $S$ using fresh signs. For one batch draw $n_*=2^{20}$ independent sign vectors and use the same responses to form
\[
 \widehat u_i=\frac1{n_*}\sum_{j=1}^{n_*}(\sigma_j)_i A(\sigma_j)
 \qquad (i\in S).
\]
For a single exact response, $\E[\sigma_i(u\cdot\sigma)]=u_i$ and $\E[(\sigma_i(u\cdot\sigma))^2]=\sum_{j\in S}u_j^2\le W^2$. Consequently a batch misses $u_i$ by more than $W/256$ with probability at most $1/16$. The perturbation adds at most $\delta$, giving total error less than $W/192$ on the good event. Take coordinatewise medians over the smallest odd number $l\ge\log_2(40d)$ of batches. A union bound over coordinates and subsets of bad batches bounds the failure probability by $d2^l(1/16)^{l/2}\le1/40$. Thus the coordinate $i$ with smallest estimate satisfies $u_i<-W/64+2W/192=-W/192$ when the winner has the stated property and estimation succeeds. The cost of this step is $O(\log(2d))$ requests.

Finally reject only if $f(x)>f(x+he_i)$, using the actual two function values. Accept if the winner was discarded. This last comparison ensures one-sided error for every choice of coins. In the accurate case $A(e_i)<0$ at the selected coordinate. The total cost is $O(m+\log(2d))=O(m)$.

\subsection{Implementing all requests with values}\label{couplingsec}
The choice of a winner depends on earlier responses. We now show how to control the errors in \eqref{sketcherr} for every possible winner at once. Before any answers are read, generate independent sign tables for every candidate, including all potential rounds and the final coordinate estimates for \emph{each} possible winner. Also include every coordinate direction $e_i$ at each candidate. Let $s_0$ be the nonadaptive repetition count and $l$ the median count. For either algorithm the number of potential directions is bounded by
\[
 P=m\left[d+2^{20}l+3\cdot2^{18}\left(s_0+
              \sum_{s=1}^{\log_2 m}\lceil20s^2/\eta_s^2\rceil\right)\right].
\]
Only directions actually used are queried. Set
\begin{equation}\label{signedN}
              N=\ceil{10240\,d^2 P/\delta^2}.
\end{equation}
Each potential direction is independent of its candidate's $x,h$ since the entire table is formed from subset and sign randomness. Lemma~\ref{square} for fixed signed directions and Markov's inequality show that the probability of being retained with $|D_h^v f(x)-u\cdot v|\ge\delta/2$ is at most $256d^2/(N\delta^2)$. A union bound makes the total failure probability at most $1/40$.

For clarity, the preceding probability estimates on the sign experiments need no conditioning on this simultaneous event. For the analysis only, set
\[
 A(v)=\max\{u\cdot v-\delta,\ \min\{u\cdot v+\delta,A_{\rm obs}(v)\}\}.
\]
Conditional on the candidates, this response function is fixed before any signs are drawn. On the simultaneous event all requested responses are unchanged, so the actual and modified runs coincide, even adaptively. On a monotone input, $A_{\rm obs}(e_i)\ge0$. The event that some retained candidate has $u_i<-\delta$ is contained in the simultaneous failure event because every $e_i$ was included. Outside this exceptional set of candidate lists the clipping interval has nonnegative upper endpoint for $v=e_i$, so $A(e_i)\ge0$. The bit and tournament bounds apply conditional on the candidates alone.

On a far input the four failure probabilities for the adaptive algorithm, in order of candidate selection, tournament, coordinate recovery and simultaneous accuracy, sum to at most $(1+2+1+1)/40$. The nonadaptive algorithm has error at most $3/40$ on a far input by the candidate, majority and simultaneous bounds. On a monotone input, either simultaneous accuracy fails or the run agrees with the clipped run on a nonexceptional list. The error is therefore at most $2/40$.

We may use the actual quotient at $x$ or round $x$ down on a dyadic mesh $\Delta\le\delta h/(8\sqrt d)$ as in Section~\ref{uppersec}. With the largest such mesh both $h$ and $1-h$ are grid points. Retain the rounded point exactly when all its coordinates are in $[h,1-h)$, agreeing with the original decision almost surely. Rounding changes every quotient by at most $\delta/4$, so the same coupling applies. Each location uses $O(N+\log(2dR))$ bits per coordinate for fixed $p$. This is polynomial in $d,R$ even though the step itself may be exponentially small. No rounding of oracle answers is assumed. Each quotient costs two values, and $m=O_p(R^r\log(2d))$, proving Theorem~\ref{joint}.\qed

\section{Why a logarithm is needed for prescribed tests}\label{lowersec}
We prove Theorem~\ref{lower}. The affine example of \cite[Theorem~4.2]{P24} hides a single coordinate with negative slope among small positive slopes. For the additional logarithmic factor we use several magnitudes $a$ of the hidden slope. At each magnitude we restrict the decrease to a region of volume proportional to $\tau/a$. This keeps the input far from monotone while limiting the probability that one prescribed test detects it. Throughout this section $\tau=1/R$, and the normalization is $M=1$.

\paragraph{A single scale.}
For $R\ge8$ take $i$ uniform in $\{1,\ldots,d\}$ and use
\[
 f_i(x)=(2\sqrt d)^{-1}\sum_{j\ne i}x_j-4\tau x_i .
\]
The Lipschitz constant is at most one. Pairing $x_i=t$ and $x_i=1-t$ for $0<t<1/2$ gives $d_1(f_i)\ge 4\tau\int_0^{1/2}(1-2t)\dd t=\tau$. A direction $v\succeq0$ of positive sum can detect $i$ only if
\[
 v_i/\textstyle\sum_j v_j> (1+8\tau\sqrt d)^{-1}.
\]
For a value pair use $v=y-x$. Thus any fixed test succeeds with probability at most $(1+8\tau\sqrt d)/d$. For $8\le R\le R_0$ with a fixed absolute $R_0$, this is $O(1/\sqrt d)$ and gives the required lower bound by a union bound.

The additive $1/d$ here matters when $R$ grows. To see the relation to the support count in \cite[Theorem~4.2]{P24}, write $n_v=|\{i:v_i>0\}|$ and let $j$ minimize the positive entries of $v$. Then
\[
 \sum_{k\ne j}v_k\ge(n_v-1)v_j .
\]
Equality holds when all positive entries are equal. Thus the sum excluding $j$ in that argument contributes $n_v-1$, leaving an additive $1/d$ in the bound on detection probability. An example is $v=e_i$, which detects the hidden index with probability exactly $1/d$, even as $\tau\downarrow0$. Theorem~\ref{fixed} below shows why an $\Omega(\sqrt d\,R)$ lower bound cannot hold uniformly in $d,R$ under Definition~4.1 of \cite{P24}.

\paragraph{Localizing the negative slope.}
Let $m=\ceil{\log R}$, $n=d-m$, and suppose $n\ge d/2$. Write a point as $(x,y)\in[0,1]^n\times[0,1]^m$. Use the scales
\begin{equation}\label{ranges}
 a=2^j a_0,\quad j=0,1,\ldots,\qquad
 a_0=\max\{16\tau,n^{-1/2}\},\qquad a\le a_1=\frac1{256\sqrt m}.
\end{equation}
The upper cutoff is $a_1$. We first assume the range is nonempty and count the scales at the end of the proof. For each such $a$ put $\mu=8\tau/a\le1/2$. Let $U_1,\ldots,U_m$ be independent uniform variables on $[0,1]$ and choose $b$ by $\Prob\{\sum_j U_j\le b\}=\mu$. Integrating the last coordinate successively gives $\operatorname{vol}\{u\in[0,\infty)^m:\sum_j u_j\le b\}=b^m/m!$. Since $\log(m!)\ge\int_1^m\log t\dd t\ge m\log(m/e)$, the inequality $\mu\le b^m/m!$ implies $b\ge(m/e)\mu^{1/m}\ge m/e^2$, since $\mu\ge1/R$ and $m\ge\log R$. Put $\ell=1/32$. Scaling the sublevel set by $1-\ell/b$ yields
\[
 \Prob\{\textstyle\sum_j U_j\le b-\ell\}
 \ge (1-\ell/b)^m\mu\ge (1-m\ell/b)\mu\ge\mu/2 .
\]
Let $\theta$ be uniform on $[0,1]^m$, let $\operatorname{dist}(t,\mathbb Z)=\inf_{j\in\mathbb Z}|t-j|$, and set
\[
 g_\theta(y)=\min\left\{1,\left(\frac{b-\sum_{j=1}^m2\operatorname{dist}(y_j+\theta_j,\mathbb Z)}{\ell}\right)_+\right\}.
\]
For uniform $U$ on $[0,1]$ and $0\le t\le1$ we have $\Prob\{2\operatorname{dist}(U,\mathbb Z)\le t\}=t$. Translation modulo one preserves uniform measure, so for fixed $y$ and random $\theta$ the $m$ summands are independent uniforms. The same is true for fixed $\theta$ and random $y$. Thus $\Prob_\theta\{g_\theta(y)>0\}=\mu$ at each $y$, while $\int g_\theta(y)\dd y\ge\mu/2$ for every $\theta$. The coordinate Lipschitz constants of $g_\theta$ are at most $64$.

Choose $i$ uniformly among the $n$ coordinates of $x$, independently of $\theta$, and use
\begin{equation}\label{hidden}
 f(x,y)=\frac1{2\sqrt n}\sum_{j\ne i}x_j+64a\sum_{j=1}^m y_j-a x_i g_\theta(y).
\end{equation}
Increasing one $y_j$ by $s\ge0$ changes the function by a number in $[64as(1-x_i),64as(1+x_i)]\subseteq[0,128as]$. Thus it is nondecreasing in $y$. Its Euclidean Lipschitz constant squared is at most $1/4+a^2+(128a)^2m\le1$, by the coordinate bounds and Cauchy--Schwarz. On each $i$-line the decrease has slope magnitude $a g_\theta(y)$. The single-scale pairing gives $d_1(f)\ge(a/4)\int g_\theta(y)\dd y\ge \tau$ for every input.

\paragraph{Counting across scales.}
For a prescribed pair $(x,y)\preceq(x+v,y+w)$ the change is at least
\[
 \frac{1}{2\sqrt n}\sum_{j\ne i} v_j-a v_i g_\theta(y),
\]
by first changing $x$. The same bound holds for a directional derivative in direction $(v,w)\succeq0$. For fixed query points the random shifts avoid the kinks almost surely. Indeed each translated coordinate modulo one avoids $0,1/2$, and the sum of the independent uniforms has no atom at $b$ or $b-\ell$. This also gives an extension differentiable at each fixed boundary point almost surely. No violation occurs if $\sum_j v_j=0$. Otherwise put $p_i=v_i/\sum_jv_j$. A violation requires both $g_\theta(y)>0$ and
\[
 p_i>\frac{1}{1+2a\sqrt n}\ge\frac1{3a\sqrt n}.
\]
Let $J$ be the number of scales in \eqref{ranges}. Draw one scale uniformly for the input, independently of the hidden index and shifts. The rejection probability of one test is bounded by
\begin{equation}\label{scalecount}
 \frac{8\tau}{nJ}\sum_{i=1}^n
       \sum_{a:\ 3a\sqrt n\,p_i>1}\frac1a
 \ \le\ \frac{48\tau}{\sqrt n\,J}.
\end{equation}
If $a_{\min}$ is the first contributing scale for $i$, the inner sum is at most $2/a_{\min}\le6\sqrt n\,p_i$. An empty sum is zero. Sum over $i$ and use $\sum_i p_i=1$. A union bound conditional on any prescribed list proves that $\Omega(\sqrt n\,J/\tau)$ tests are necessary to reject every far input with probability at least $2/3$.

Finally $m\le 2 d^{1-\beta}$ in the stipulated range for large $d$, so $n\ge d/2$. The ratio of the cutoffs is
\[
 \frac{a_1}{a_0}=\min\left\{\frac{R}{4096\sqrt m},
                              \frac{\sqrt n}{256\sqrt m}\right\}.
\]
For $R$ above a sufficiently large absolute constant the first term is at least $\sqrt R$ since $m=\ceil{\log R}$. For all sufficiently large $d$ depending on $\beta$ the second is at least $d^{\beta/4}$. These two estimates ensure that the range is nonempty and that
$J=1+\lfloor\log_2(a_1/a_0)\rfloor\ge c_\beta\tinylog(d,R)$
for some $c_\beta>0$, because $\min\{\tfrac12\log R,\tfrac\beta4\log d\}\ge(\beta/2)\log\min\{R,\sqrt d\}$. For the bounded range of $R$ use the single-scale argument. This proves Theorem~\ref{lower}.\qed

\section{Reduction to blocks of coordinates}\label{blockssec}
We next develop a finite-grid argument used by both remaining algorithms. Throughout, $1\le p<\infty$ and finite sets carry uniform probability measure. For $A=\{1,\dots,n\}^d$, $n\ge2$, and an array $u:A\to\R$, put
\[
 \|u\|_{p,A}^p=|A|^{-1}\sum_{x\in A}|u(x)|^p,\qquad
 D_p(u)=\min_{g\text{ monotone}}\|u-g\|_{p,A}.
\]
All orders on grids are coordinatewise and monotonicity means nondecrease. For a nonempty block $B\subseteq\{1,\ldots,d\}$ let $C_B$ be the closed convex cone of arrays monotone in $B$ with the complementary coordinates fixed. Write $D_{p,B}(u)=\min_{g\in C_B}\|u-g\|_{p,A}$. If $u_z$ denotes the restriction to the $B$-slice with complementary coordinates $z$, the minimizations separate. Thus
\begin{equation}\label{blockslice}
 D_{p,B}(u)^p=n^{-(d-|B|)}\sum_{z\in\{1,\ldots,n\}^{d-|B|}}D_p(u_z)^p ,
\end{equation}
where the empty product has one element. Minima exist by compactness of bounded closed sets in finite dimension.

\paragraph{Discretization.}
Partition $Q$ into $n^d$ boxes of side $1/n$, taking intervals closed on the left and open on the right except at $1$. In each coordinate select a nondecreasing sequence of representatives, one in the closure of each interval. Let $u$ be the samples of $f$ on their product. For $1$-Lipschitz $f$,
\begin{equation}\label{grid}
                  |D_p(u)-d_p(f)|\le\sqrt d/n .
\end{equation}
Indeed the function equal to $u$ on these boxes is within $\sqrt d/n$ of $f$ uniformly. Its distance is $D_p(u)$. A monotone array defines a monotone step function. Conversely, for $g\in\mathcal M_p$, the array
\[
 g_A(a)=\int_{[0,1]^d} g\big((a-\mathbf 1+t)/n\big)\dd t,\qquad
 a\in A,\qquad \mathbf 1=(1,\ldots,1)
\]
is monotone by comparing the two integrands at the same $t$. By Jensen's inequality,
$|u(a)-g_A(a)|^p\le\int_{[0,1]^d}|u(a)-g((a-\mathbf 1+t)/n)|^p\dd t$.
Averaging in $a$ proves the claim.

\begin{lem}\label{blocks}
For a partition $\mathcal B$ of the coordinates into blocks,
\begin{align}
 \max_{B\in\mathcal B}D_{p,B}(u)&\le D_p(u)\le 2\sum_{B\in\mathcal B}D_{p,B}(u),\label{tri}\\
 D_2(u)^2&\le\sum_{B\in\mathcal B}D_{2,B}(u)^2,\label{sqtri}\\
 D_p(u)^p&\le4\sum_{B\in\mathcal B}D_{p,B}(u)^p\qquad (1<p<2).\label{ptri}
\end{align}
\end{lem}

\begin{proof}
Write $P_B$ for the nearest point map onto $C_B$ for the normalized Euclidean norm $\|\cdot\|_{2,A}$, with inner product $(u,v)_A=|A|^{-1}\sum_x u(x)v(x)$. It acts separately on slices. For $a=P_Bu$, $b=P_Bv$, testing the two projection inequalities against the pointwise minimum and maximum, respectively, gives
\[
 \|(a-b)_+\|_{2,A}^2\le(u-v,(a-b)_+)_A .
\]
In particular, $u\le v$ implies $P_Bu\le P_Bv$ pointwise. If $u\in C_{B'}$ for a disjoint block $B'$, two $B$-slices ordered in $B'$ are pointwise ordered. Applying the same order-preserving projection to both slices shows $P_Bu\in C_{B'}$. It commutes with addition of constants and preserves sums by optimality under addition of a constant. For all real $t$,
\[
 \sum_x(P_B u-P_B v-t)_+(x)\le\sum_x(u-v-t)_+(x).
\]
Indeed $P_B\max\{u,v+t\}\ge\max\{P_Bu,P_Bv+t\}$ and summation gives the claim. Interchange $u,v$ and add at $t=0$ for $p=1$. For $p>1$ integrate the sum of both inequalities over $t>0$ with weight $p(p-1)t^{p-2}$, using $s^p=p(p-1)\int_0^\infty(s-t)_+t^{p-2}\dd t$ for $s\ge0$. Hence $P_B$ contracts all these norms. Since $P_Bg=g$ on $C_B$, $\|u-P_Bu\|_{p,A}\le2D_{p,B}(u)$. Enumerate the blocks as $B_1,\ldots,B_b$ and let $T_j=P_{B_1}\cdots P_{B_j}$, $T_0u=u$. Each projection preserves monotonicity in the other blocks, so $T_bu$ is monotone in all coordinates. Contractivity gives
\[
 \|u-T_bu\|_{p,A}\le\sum_{j=1}^b\|T_{j-1}u-T_{j-1}P_{B_j}u\|_{p,A}
 \le2\sum_{j=1}^b D_{p,B_j}(u).
\]
The lower bound in \eqref{tri} follows by inclusion.

For \eqref{sqtri} let $r_B(u)=u-P_Bu$, $E_B(u)=\|r_B(u)\|_{2,A}^2/2$, and $E=\sum_BE_B$. Each $E_B$ is convex by convexity of $C_B$ and of the squared norm. Its gradient for $(\cdot,\cdot)_A$ is $r_B$, by the two-minimizer argument following \eqref{firm}. Since $P_B$ contracts distances and preserves $C_{B'}$ for $B'\ne B$,
\[
 (r_{B'}(u),r_B(u))_A\ge E_{B'}(u)-E_{B'}(P_Bu)\ge0\quad(B\ne B').
\]
Therefore $\|\nabla E\|_{2,A}^2\ge2E$. Solve $v'=-\nabla E(v)$ with $v(0)=u$, possible globally by Lipschitz continuity. Up to the first zero of $E$,
\[
 \frac{\dd}{\dd t}E(v)=-\|v'\|_{2,A}^2\le-2E(v),\qquad
 -\frac{\dd}{\dd t}\sqrt{2E(v)}
       =\frac{\|v'\|_{2,A}^2}{\sqrt{2E(v)}}\ge\|v'\|_{2,A}.
\]
After hitting zero the path is constant. Otherwise $E(v)\to0$ and the length bound gives a limit. In either case the endpoint is monotone and within $\sqrt{2E(u)}$ of $u$, proving \eqref{sqtri}.

To deduce \eqref{ptri}, form disjoint pairs by successively taking a largest positive drop $\Delta=u(x)-u(y)$ with $x\preceq y$ among the remaining points and deleting both endpoints until none remains. Denote the pairs by $\mathcal P$. Assign both endpoints their drop as a cost $c$, and put $c=0$ at unmatched points. For any $x\preceq y$ with $u(x)>u(y)$, when the first of $x,y$ was deleted, the pair was still available. Its drop was therefore at most the cost at the first deleted endpoint. In particular $u(x)-u(y)\le c(x)+c(y)$ for all $x\preceq y$. This proves
\[
 u(y)-c(y)\le g(y):=\max_{x\preceq y}(u(x)-c(x))\le u(y)+c(y).
\]
The function $g$ is monotone, so $|u-g|\le c$. We have
\begin{equation}\label{greedy}
 D_p(u)^p\le(2/|A|)\sum_{(x,y)\in\mathcal P}|u(x)-u(y)|^p .
\end{equation}
For $r>0,t\in\R$, let $H_{r,t}(s)=\min\{1,((s-t)/r)_+\}$. For $a>b$ substitute $t=b+(a-b)v$ and $r=(a-b)q$. By symmetry the resulting identity holds for all real $a,b$ and reads
\[
 \int_0^\infty r^{p-2}\int_\R|H_{r,t}(a)-H_{r,t}(b)|^2\dd t\dd r
 =c_p|a-b|^p .
\]
Here $c_p$ is the integral at $(a,b)=(1,0)$, positive and finite since the inner integral there is at most $(1+r)\min\{1,r^{-2}\}$. For $h=H_{r,t}\circ u$, the squared drop on any pair in $\mathcal P$ is at most twice the sum of the squared errors at its endpoints against a monotone array. Thus
\[
 \frac{1}{2|A|}\sum_{(x,y)\in\mathcal P}|h(x)-h(y)|^2
 \le D_2(h)^2\le\sum_{B\in\mathcal B}\|h-H_{r,t}\circ g_B\|_{2,A}^2 ,
\]
where each $g_B\in C_B$ minimizes the $p$-error for $u$. Integrate, cancel $c_p$, and use \eqref{greedy}.
\end{proof}

\subsection{The exact cube constant in the square case}
For every $d\ge1$,
\begin{equation}\label{sharp2}
                 d_2(f)\le \pi^{-1}\bigg(\int_Q|\nabla^- f|^2\dd x\bigg)^{1/2}
\end{equation}
with the best possible constant. Indeed on an absolutely continuous coordinate line $w$ of a Lipschitz input, put $a(t)=\int_0^t(w'(s))_-\dd s$. The function $w+a-\int_0^1a$ is nondecreasing and its squared error is at most $\pi^{-2}\int_0^1(w')_-^2$. To see the latter bound, expand the even period-two extension of $a$ in Fourier modes $e^{\mathrm i\pi jt}$, $j\in\mathbb Z$, $\mathrm i^2=-1$. Subtracting its mean removes mode zero and differentiation multiplies each remaining coefficient by $\mathrm i\pi j$, so the assertion follows by Parseval.

For the passage to $Q$, let $u$ be the array of box averages of $f$ on the grid of side $1/n$. Its associated step function differs from $f$ by at most $M\sqrt d/n$. For each coordinate $i$, apply the line construction with $w(t)=f(x_1,\ldots,x_{i-1},t,x_{i+1},\ldots,x_d)$. It gives a measurable approximation nondecreasing on almost every such line, using the almost everywhere derivative as in \cite[Section~4.9]{EG}. Its box averages belong to $C_{\{i\}}$. Jensen's inequality gives $D_{2,\{i\}}(u)^2\le\pi^{-2}\int_Q(\partial_i f)_-^2\dd x$. Use \eqref{sqtri} and let $n\to\infty$. Finally $f(x)=\cos(\pi x_1)$ has zero mean and nonpositive inner product with each monotone $g$, by pairing $t$ and $1-t$ on each first-coordinate line. Thus zero minimizes the error, $d_2(f)^2=1/2$ and $\int_Q|\nabla^-f|^2\dd x=\pi^2/2$.

\section{Optimal dependence on proximity at fixed dimension}\label{fixedsec}
We prove Theorem~\ref{fixed} with $d$ and $p$ fixed and $\tau=1/R\downarrow0$. The tester first checks long edges on a net of parallel lines. If no checked edge decreases, Lipschitz continuity bounds the size of any remaining decrease on those scales. We then choose random edges using these bounds as weights. The lower bound conceals a single local perturbation of the zero function.
\subsection{Controlling the error by dyadic comparisons}
Choose $m=2^J\ge4\sqrt d/\tau$ minimally and use the grid $\{0,1/m,\ldots,1\}^d$. This choice fits \eqref{grid} with $n=m+1$, since $l/(m+1)\le l/m\le(l+1)/(m+1)$ for $0\le l\le m$. Let $u$ be its array of values. Put $h_j=2^{-j}$ for $0\le j\le J$. For axis $i$ and transverse grid point $z$ (the other $d-1$ coordinates), write $u_z(t)$ for the restriction to that line, with $i$ implicit. Define
\begin{equation}\label{drops}
 \Delta_{ij}(z,l)=\big(u_z(lh_j)-u_z((l+1)h_j)\big)_+,\qquad
 l\in\{0,\ldots,2^j-1\}.
\end{equation}
At each $i,j$ take $z,l$ uniform and independent. The empty transverse product for $d=1$ is a singleton. We claim
\begin{equation}\label{dydist}
 D_p(u)\le 8\sum_{i=1}^d\sum_{j=0}^J
                          (\E_{z,l}\Delta_{ij}^p)^{1/p}.
\end{equation}

Indeed fix a line and write $w=u_z$. Keep the value at $0$ and raise the value at $1$ to $\max\{w(0),w(1)\}$. At level $j\ge1$ insert every new midpoint by clipping its original value to the interval between its already assigned neighbors. This produces a nondecreasing array. Specifically, if $s<r$ are consecutive old points with assigned values $v(s)\le v(r)$, put $t=(s+r)/2$ and
\[
 v(t)=\max\{v(s),\min\{w(t),v(r)\}\}.
\]
The error $|v(t)-w(t)|$ is at most $\max\{|v(s)-w(s)|,|v(r)-w(r)|\}$ plus
\[
                 \max\{(w(s)-w(t))_+,(w(t)-w(r))_+\}.
\]
Thus the maximum error in each refined interval is bounded by the sum of these charges over its ancestor intervals, including the initial endpoint charge. At a grid point choose one final interval containing it, breaking ties arbitrarily, and use the ancestors of that same interval at every level. Thus each point is charged at most once per level. Each level-$j$ midpoint charge applies only inside its parent interval of length $2h_j$. Its fraction of grid points is at most $(2mh_j+1)/(m+1)\le 3h_j$. The $p$th power of the charge is at most the sum of the $p$th powers of its two drops. The triangle inequality on the product grid therefore gives
\[
 D_{p,\{i\}}(u)\le 3^{1/p}\sum_{j=0}^J(\E_{z,l}\Delta_{ij}^p)^{1/p}.
\]
For $j=0$ the same estimate follows directly from the initial charge. Apply \eqref{tri} to obtain \eqref{dydist}.

\subsection{The tester}
Put $\rho=\tau^{p/(d+p)}$ and use the caps
\begin{equation}\label{caps}
 b_j=\begin{cases}h_j,& h_j\le\rho,\\
 \rho(\rho/h_j)^{1/(2d)},& h_j>\rho .
 \end{cases}
 \qquad B=\sum_{j=0}^J b_j\le C_d\rho .
\end{equation}
The fine scales contribute at most $2\rho$. Reading the coarse scales from the smallest $h_j$ to the largest gives a series bounded by $\rho/(1-2^{-1/(2d)})$. Prepare both lists of comparisons before querying the function. Reject if any listed comparison witnesses a decrease.
\begin{enumerate}
\item For every $i,j$ with $h_j>\rho$, test every edge in \eqref{drops} at all transverse points in a $b_j/2$-net of the transverse grid in Euclidean distance. Divide each transverse axis into $\lceil2\sqrt d/b_j\rceil$ equal intervals and take one transverse grid point in each occupied cell. Every transverse grid point is then within $b_j/2$ of a selected one. For $d=1$ use the sole empty tuple.
\item In each of $\lceil\log(3)(16dB/\tau)^p\rceil$ independent trials choose $i$ uniformly, $j$ with probability $b_j/B$ and $(z,l)$ as in \eqref{drops}. Test that edge.
\end{enumerate}
The first list uses at most
\[
 C_d\sum_{h_j>\rho} h_j^{-1}b_j^{-(d-1)}
 = C_d\rho^{-d}\sum_{h_j>\rho}(\rho/h_j)^{1-(d-1)/(2d)}
 \le C'_d\rho^{-d}
\]
queries. The second uses $O_{d,p}((\rho/\tau)^p)=O_{d,p}(\rho^{-d})$. A monotone input passes both. If the first list passes, every $\Delta_{ij}\le b_j$. For fine scales this follows from the Lipschitz bound, and for coarse scales moving the two endpoints from the nearest net line changes their difference by at most $b_j$. Let $P$ be the success probability of a single trial in the second list, meaning the probability of a strictly positive drop. Equation \eqref{dydist} and concavity of $x^{1/p}$ yield
\[
 D_p(u)\le8\sum_{i,j} b_j\,\Prob_{z,l}(\Delta_{ij}>0)^{1/p}
         \le8dB\,P^{1/p}.
\]
If $d_p(f)\ge\tau$, then $D_p(u)\ge3\tau/4$ by \eqref{grid}. Thus $P\ge(3\tau/(32dB))^p\ge(\tau/(16dB))^p$. The chance that the second list misses every decrease is at most $\exp[-P\log(3)(16dB/\tau)^p]\le1/3$.

These lists also give a tester in the independent-sampling model of \cite[Definition~4.1]{P24}. If the concatenated list has length $l$ then a uniform entry from a fresh list witnesses a decrease with probability at least $2/(3l)$ on a far input, since the expected number of witnesses is at least $2/3$. Repeat this single-pair experiment $\lceil(3l/2)\log 3\rceil$ times. This observation makes the distinction between the parameter regimes in Section~\ref{lowersec} necessary even for that model.

\subsection{A lower bound for unrestricted queries}
We adapt the hidden local perturbation of \cite[Theorem~6.4]{P23}. For $0<r<1/16$, pack $N\ge c_d r^{-d}$ disjoint closed cubes of radius $r$ in the maximum norm in $[1/4,3/4]^d$, by spacing centers $3r$ apart. For a uniformly chosen center $z$ let
\[
               f_z(x)=(r-\max_i|x_i-z_i|)_+ .
\]
Its Euclidean Lipschitz constant is at most one. Each $x$ in the concentric cube of radius $r/2$ has $f_z(x)\ge r/2$ and $f_z(x+2re_1)=0$. The two cubes in this comparison are disjoint and contained in $Q$, since $3/4+5r/2<1$. For every monotone $g$, the sum of its two absolute errors is at least $r/2$. Use $a^p+b^p\ge 2^{1-p}(a+b)^p$ for $a,b\ge0$ and integrate over the inner cube of volume $r^d$. This gives $d_p(f_z)^p\ge2^{1-p}r^d(r/2)^p$. Choose $r=(2^{2p-1}\tau^p)^{1/(d+p)}$, which is small enough for sufficiently small $\tau$.

Couple any randomized tester to its run with the same random coins on the zero function. Until a queried point lies in the selected closed cube, values and all derivative responses agree, even when the queries are chosen adaptively. The same convention for boundary queries is used for both inputs. A run with at most $q$ queries on zero intersects at most $q$ of the disjoint cubes. Therefore the rejection probabilities differ on average by at most $q/N$. The required gap is at least $1/3$, giving $q\ge N/3$. This completes Theorem~\ref{fixed}.\qed

\section{Estimating distance with a sublinear factor}\label{approxs}
One observed decrease certifies a violation of monotonicity. To estimate distance we will count disjoint decreases at a random threshold. We first construct a sparse graph on a block of $k$ coordinates. We then estimate the fraction of matched vertices by querying a neighborhood of one random vertex. Finally we use \eqref{blockslice} and Lemma~\ref{blocks} to combine the block estimates.

Throughout this section $n\ge2$ is a power of two, $A_k=\{1,\ldots,n\}^k$, $N=n^k$, and $u$ is an array on $A_k$. All graphs here are simple and undirected. For a graph $J=(A_k,E)$ its edges are unordered pairs $\{x,y\}$ of distinct vertices, and $\deg_J(x)=|\{y:\{x,y\}\in E\}|$. A matching is a subset of $E$ with no common endpoints. It is maximal if no edge can be added and maximum if its cardinality is largest. A vertex cover is a set $C\subseteq A_k$ with $C\cap e\ne\varnothing$ for every $e\in E$. For $t>0$, let $G_t$ have vertex set $A_k$ and edges
\[
 \{x,y\}\quad\text{where}\quad x\preceq y,\qquad u(x)-u(y)>t.
\]
Write $\nu(G)$ for the largest size of a matching in $G$, and $\nu_t=\nu(G_t)$.

\subsection{A sparse set of comparisons}
\begin{lem}\label{sparse}
There is a random comparison graph $H$ independent of $u,t$, of maximum degree at most
\begin{equation}\label{graphdeg}
       D=2R_0\,3^k(1+\log_2 n)^k,\qquad
       \eta=(4k)^{-k},\quad \sigma=\eta/(2\cdot4^k),\quad
       R_0=\ceil{64\sigma^{-2}\log(2N)} ,
\end{equation}
such that for each fixed $u,t$,
\begin{equation}\label{graphineq}
       \Prob\{\nu(H\cap G_{t/2})\ge\nu_t/8\}\ge 3/4 .
\end{equation}
The intersection retains only edges in both graphs. Each neighborhood in $H$ can be generated without reading the array.
\end{lem}

\begin{proof}
\emph{Step 1. Boxes containing few uncovered points.}
For $C\subseteq A_k$ and coordinate $i$ let $E_i(C)$ consist of points which start an interval in the positive $i$-direction, possibly a singleton, having at least a fraction $1-\delta$ in $C$, where $\delta=1/(4k)$. In symbols,
\[
 E_i(C)=\left\{x\in A_k:\ \exists\,1\le l\le n-x_i+1,\quad
   \sum_{s=0}^{l-1}\one_C(x+se_i)\ge (1-\delta)l,\quad l\in\mathbb N\right\}.
\]
On each line take the leftmost eligible start and one witnessing interval, then continue strictly beyond its right endpoint. These disjoint intervals cover the eligible starts, so $|E_i(C)|\le |C|/(1-\delta)$. In particular
\[
 C\subseteq C^*:=E_k\cdots E_1(C),\qquad
 |C^*|\le (1-\delta)^{-k}|C|\le2|C|.
\]
For $x\preceq y$ define $[x,y]=\prod_i\{x_i,\ldots,y_i\}$. If the fraction of $[x,y]$ outside $C$ is at most $\delta^k$, then $x\in C^*$. Indeed at most a fraction $\delta^{k-1}$ of the first-coordinate lines in the box have missing fraction greater than $\delta$. Thus on the face with coordinate $1$ fixed at $x_1$, the fraction outside $E_1(C)$ is at most $\delta^{k-1}$. Repeat on this face, using the interval test directly at the last coordinate. Consequently every box starting outside $C^*$ has more than an $\eta$ fraction outside $C$.

\emph{Step 2. Construction.}
For every vector of dyadic side lengths $(l_1,\ldots,l_k)$ with $1\le l_i\le n$, partition $A_k$ into aligned cells of those lengths, starting at index $1$ on each axis. For each ordered pair of cells $(B,B')$ whose cell indices differ by at most one in every coordinate, including $B=B'$, draw $R_0$ independent uniform bijections $B\to B'$. Use independent choices for distinct lengths and ordered pairs. Insert all comparable, distinct source-image pairs as edges, removing duplicates. Counting images and preimages gives \eqref{graphdeg}. A bijection need only be generated on demand. Upon an unexposed forward or inverse request draw uniformly from the unused opposite side and store both directions. This produces the same law as a full random bijection.

\emph{Step 3. Excluding small covers.}
The assertion is immediate for $\nu_t=0$. Otherwise fix a maximum matching of $G_t$ and a deterministic set $C$ with $|C|\le\nu_t/4$. At least $\nu_t-3|C|\ge\nu_t/4$ of its oriented pairs $x\preceq y$ have $x\notin C^*$ and $y\notin C$. For each such pair and every $z\in[x,y]\setminus C$,
\[
 u(x)-u(z)>t/2\quad\text{or}\quad u(z)-u(y)>t/2 .
\]
Hence one endpoint has more than $\eta|[x,y]|/2$ target points outside $C$ forming edges of $G_{t/2}$. Choose this endpoint as the source. All selected sources are distinct and outside $C$.

Round each side length of $[x,y]$ up to the next power of two, leaving powers of two unchanged. The box meets at most $2^k$ cells at that scale. Each such cell has at most $2^k|[x,y]|$ points and is a neighbor of the source cell in Step 2. Thus one target cell contains at least a $\sigma$ fraction of valid targets. Assign this ordered cell pair and scale to the source, without using the random bijections.

Group the sources by assigned scale and cell pair. In a group of $s$ sources and cell size $b$, expose a single bijection at the first $\min\{s,\lceil\sigma b/2\rceil\}$ sources, in a fixed order. At each exposure fewer than $\sigma b/2$ images have been used. Thus the conditional hit probability is at least $\sigma/2$. Since $s\le b$, we expose at least $\sigma s/2$ images. The probability of no hit is at most $(1-\sigma/2)^{\sigma s/2}\le\exp(-\sigma^2s/4)$. A hit leaves an edge uncovered by $C$. Independence over groups and repetitions bounds the probability that $C$ covers $H\cap G_{t/2}$ by
\[
                 \exp(-R_0\sigma^2\nu_t/16).
\]
There are at most $(2N)^{\nu_t}$ candidate sets, for instance by encoding each as a padded list. The union bound and \eqref{graphdeg} bound the failure probability by $(2N)^{\nu_t}e^{-4\nu_t\log(2N)}=(2N)^{-3\nu_t}<1/4$. The endpoints of any maximal matching cover all edges, so absence of a cover of size at most $\nu_t/4$ implies \eqref{graphineq}.
\end{proof}

\subsection{Reading a random matched vertex}
Fix a realization $J=H\cap G_{t/2}$ with maximum degree at most $D$. A neighborhood in $J$ can be read with at most $D+1$ value queries by filtering the corresponding neighborhood in $H$. We describe two ways of generating a bit $Y$ whose conditional mean satisfies
\begin{equation}\label{matchbit}
             \frac{\nu(J)}{2N}\ \le\ \E[Y\mid J]\ \le\ \frac{2\nu(J)}N .
\end{equation}

\paragraph{Nonadaptive option.}
For $s=\ceil{\log_2(4D)}$ rounds give the remaining edges fresh independent uniform priorities in $[0,1]$. Select every edge of strictly smallest priority among edges incident to either endpoint. Record it in the matching and delete its endpoints and incident edges. Conditional on the current graph, an edge $xy$ has selection probability $1/(\deg(x)+\deg(y)-1)$. Let $E_j$ be the remaining edges before round $j$ and $S_j$ the selected ones. For $e=\{x,y\}\in E_j$ put $c_e=\deg(x)+\deg(y)-1$ in the current graph. A selected edge deletes $c_e$ incident edges, including itself. Each deletion can be counted at most twice because $S_j$ is a matching. Thus
\[
 \E[|E_j|-|E_{j+1}|\mid E_j]\ge \tfrac12\sum_{e\in E_j} c_e\Prob(e\in S_j\mid E_j)=|E_j|/2 .
\]
Initially there are at most $2D\nu(J)$ edges by covering with endpoints of a maximum matching. Thus the expected final number remaining is at most $\nu(J)/2$. If $a$ edges were selected and $b$ remain, $\nu(J)\le2a+b$. This gives $\E a\ge\nu(J)/4$.

Let $Y$ indicate whether an independent uniform vertex is matched. Since $\E[Y\mid J]=2\E[a\mid J]/N$ and $a\le\nu(J)$, this proves \eqref{matchbit}. Write $B_H(v,r)$ for the vertices reachable from $v$ by a path of at most $r$ edges in $H$. After one round the status of $v$ depends on edges incident to $v$ and to its neighbors, so only on $B_H(v,2)$. Each additional round needs previous survival indicators at most two edges away. Induction therefore gives radius $2s$. Querying all vertices in that neighborhood before filtering edges uses at most $(D+1)^{2s+1}$ values and is nonadaptive.

\paragraph{Adaptive option.}
Use a uniform random ordering of the edges of $J$ and greedily match free endpoints. Let $Y$ again indicate membership of a uniform independent vertex in the matching. Maximality gives \eqref{matchbit}. We use the vertex and cached edge procedures of Behnezhad \cite[Algorithms~1--2, Observation~3.4 and Theorem~3.5]{Beh}. At the root consider incident edges in order. When entering an edge at the opposite endpoint, recursively check only earlier edges at that endpoint, in order, stopping at the first successful one. The entering edge succeeds exactly when none succeeds. Cache the answer for the edge and the endpoint. In particular, if $T(v,\pi)$ counts recursive edge calls for a uniform vertex $v$ and an independent uniform ordering $\pi$ of the edges on a fixed $J$, the cited theorem gives
\[
 \E_{v,\pi}T(v,\pi)=O(\bar d\log(2N)),\qquad
 \bar d=N^{-1}\sum_{x\in A_k}\deg_J(x)\le D .
\]
We generate independent continuous ranks as needed, using the same rank whenever an edge reappears. With one neighborhood per call and one at the root, the expected number of value queries is $O((D+1)^2\log(2N))$.

\subsection{From matched vertices to a distance estimate}
Let $U=\sqrt d$, which bounds the range length of any slice of a $1$-Lipschitz cube input. On a fixed slice choose $T=U W^{1/p}$ with $W$ uniform on $(0,1)$, independent of $H$. In particular $\Prob(T<z)=(z/U)^p$ for $0\le z\le U$. Use $t=T$ in the preceding construction. Then
\begin{equation}\label{bitdist}
               \frac{D_p(u)^p}{64}\le U^p\E Y\le 2\cdot4^pD_p(u)^p .
\end{equation}
Indeed \eqref{graphineq} and \eqref{matchbit} imply
$\nu_t/(32N)\le\E[Y\mid T=t]\le2\nu_{t/2}/N$. The pairs in \eqref{greedy} with drop greater than $T$ form a matching in $G_T$. Each pair of drop $\Delta$ qualifies with probability $(\Delta/U)^p$. Thus
\[
 U^p\E Y\ge \frac{U^p}{32N}\E\nu_T
  \ge\frac1{32N}\sum_{(x,y)\in\mathcal P}|u(x)-u(y)|^p
  \ge D_p(u)^p/64 .
\]
For any monotone $g$, each pair in $G_{T/2}$ has an endpoint $x$ with $|u(x)-g(x)|>T/4$. Thus $U^p\E \nu_{T/2}\le 4^p\sum_x|u(x)-g(x)|^p$, giving the other inequality.

\begin{proof}[Proof of Theorem~\ref{estimate}]
Put $L=\log(2+d)$ and partition the coordinates into $b=\lceil d/k_0\rceil$ blocks of size at most $k_0$, with
\[
 k_0=\max\{1,\lfloor L/\log(2+L)\rfloor\}
 \quad\text{or}\quad
 k_0=\max\{1,\lfloor\sqrt L/\log(2+L)\rfloor\}
\]
for the adaptive and nonadaptive options, respectively. Define
\[
 A_p=(128\cdot4^p)^{1/p},\qquad
 F=\begin{cases}
 2b,&p=1\text{ or }p>2,\\
 (4b)^{1/p},&1<p<2,\\
 \sqrt b,&p=2 .
 \end{cases}
\]
By Lemma~\ref{blocks}, $\max_B D_{p,B}(u)\le D_p(u)\le F\max_B D_{p,B}(u)$. Choose $n$ to be the smallest power of two at least $4A_p F\sqrt d/\alpha$. Use interval midpoints in \eqref{grid} and denote the full array by $u$. It is accessed only at queried locations.

For each block $B$, take independent samples of $U^pY$, each time fixing the complementary grid coordinates uniformly, drawing $T$ and a fresh graph on the slice, and performing the chosen matching procedure. Denote the expectation by $S_B$ and the empirical mean by $\widehat S_B$. Averaging \eqref{bitdist} over the slices by \eqref{blockslice} gives
\[
 D_{p,B}(u)^p/64\le S_B\le 2\cdot4^p D_{p,B}(u)^p .
\]
Set $\xi=(\alpha/(2F))^p/128$. Take $m_0=\lceil 6b U^{2p}/\xi^2\rceil$ samples per block. Since each sample lies in $[0,U^p]$, Chebyshev's inequality and a union bound give
\[
 \Prob\{\max_B|\widehat S_B-S_B|>\xi\}\le \frac{b U^{2p}}{m_0\xi^2}\le\frac16 .
\]
Return
\[
 V_0=F\big(64\max_B(\widehat S_B-\xi)_+\big)^{1/p},\qquad
 \widehat D=\big(V_0-A_p F\sqrt d/n\big)_+ .
\]
On the event $\max_B|\widehat S_B-S_B|\le\xi$, we have $D_p(u)-F(128\xi)^{1/p}\le V_0\le A_p F D_p(u)$, using $(a+b)^{1/p}\le a^{1/p}+b^{1/p}$ for $a,b\ge0$. Indeed $D_p(u)^p\le F^p\max_B64 S_B\le V_0^p+128F^p\xi$. By \eqref{grid},
\[
 d_p(f)-\alpha/2-(1+A_pF)\sqrt d/n\le\widehat D\le A_p F d_p(f).
\]
This proves \eqref{estimateineq} with $\nu=A_p F$, including when the true distance is zero. Since $b=\lceil d/k_0\rceil$, these are the claimed factors $O_p(b^{\theta_p})$.

\emph{Query count.} Put $H_0=\log(2+d/\alpha)$. Then $\log(2n)=O_p(H_0)$ and $\log(2N)=O_p(k_0H_0)$ on every block. Formula \eqref{graphdeg} gives
\[
 \log(D+1)=O_p(k_0\log(2+H_0)).
\]
For the adaptive choice this is $O_p(H_0)$, and for the nonadaptive choice it is $O_p(\sqrt{H_0})$, since $L\le H_0$ and $x^\theta/\log(2+x)$ is eventually increasing for $\theta=1,1/2$. Therefore the adaptive expected cost and the nonadaptive worst-case cost are each polynomial in $d,1/\alpha$. The preceding concentration estimate concerns the algorithm without a query cap. In the adaptive version let $C$ be a uniform polynomial upper bound on its expected total query count $Q_{\rm tot}$. Run it with the same random choices but return zero if the next query would exceed $\lceil6C\rceil$. The two outputs agree on $\{Q_{\rm tot}\le6C\}$. Markov's inequality loses at most $1/6$ in success probability, completing the proof.
\end{proof}

\paragraph{Scope and provenance.}
This manuscript expands \texttt{hexagon:2612.11963v1}, \emph{A sharp directed $L^1$ Poincar\'e inequality on the cube}. The fixed-constraint sharpness proof, the quantitative deficits, the estimates for $1<p<\infty$ and the algorithms are additions. OpenAI ChatGPT was used to develop the arguments, write the manuscript and check the proofs. Most of the text was generated by AI. A human has understood most of the earlier argument and checked parts of it. No claim of human verification is made for the additions. The proofs have not been formally verified.

\end{document}